\documentclass[10pt,a4paper]{article}
\usepackage[hmargin=21mm,top=21mm,bottom=22mm,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,xcolor,tikz,fancyhdr}
\usetikzlibrary{arrows.meta}
\usepackage[unicode]{hyperref}
\definecolor{deep}{HTML}{103E51}
\definecolor{sea}{HTML}{006D70}
\definecolor{rust}{HTML}{A14326}
\hypersetup{colorlinks=true,linkcolor=deep,citecolor=sea,urlcolor=deep,
 pdftitle={Karlin's endpoint conjecture for intermediate derivatives},
 pdfauthor={Mingchang Liu}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem*{mainthm}{Theorem A}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\title{\bfseries\Large Karlin's endpoint conjecture for intermediate derivatives}
\author{Mingchang Liu}
\date{}
\begin{document}
\maketitle

\begin{abstract}
We prove Karlin's endpoint conjecture for the Landau--Kolmogorov
inequality. Among real \(f\in W^{n,\infty}[-1,1]\) with
\(\|f\|_\infty\le1\) and \(\|f^{(n)}\|_\infty\le\sigma\), the pointwise
supremum of \(|f^{(k)}|\) is largest at the endpoints for every
\(1\le k<n\). Shadrin proved this for \(0\le\sigma\le2^{n-1}n!\).
At and above this threshold every interior bound is strictly smaller.
The proof combines differentiation formulas, polynomial comparison,
averaging and exact rational computations. We determine how near
equality in one order constrains the higher derivatives. For fixed
\(n\ge4\), after rescaling both bounds to one, all sharp constants
fall below their critical values beyond a common length. The leading
loss is proportional to the \(n\)th power of the excess length.
\end{abstract}

\setlength{\abovedisplayskip}{8pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{8pt plus 2pt minus 3pt}
\section{Introduction}

Bounds on a function and its \(n\)th derivative together control
every intermediate derivative. On a finite interval the sharp bound
depends on where we differentiate. Karlin asked whether it is always
largest at an endpoint.

Let \(n\ge2\) be an integer and \(\sigma\ge0\). Let \(\mathcal F_{n,\sigma}\)
consist of the real functions on \([-1,1]\) with absolutely continuous
\((n-1)\)st derivative, \(\|f\|_\infty\le1\) and
\(\|f^{(n)}\|_\infty\le\sigma\), the last norm being the essential supremum.
For \(1\le k<n\) set
\[
 m_{n,k}(x,\sigma)=\sup_{f\in\mathcal F_{n,\sigma}}|f^{(k)}(x)|,
 \qquad \sigma_n=T_n^{(n)}(1)=2^{n-1}n!,
\]
where \(T_n(\cos\theta)=\cos(n\theta)\).

\begin{mainthm}
For every \(n\ge2,\ 1\le k<n\) and \(\sigma\ge0\),
\[
  \sup_{f\in\mathcal F_{n,\sigma}}\|f^{(k)}\|_\infty
                  = m_{n,k}(1,\sigma).
\]
If \(\sigma\ge\sigma_n\), then
\(m_{n,k}(x,\sigma)<m_{n,k}(1,\sigma)\) for every \(-1<x<1\).
\end{mainthm}

Reflection gives the same sharp bound at \(-1\). For an individual \(f\), however,
the maximum of \(|f^{(k)}|\) may occur in the interior.
Even the pointwise bounds can coincide below the threshold. For
\(\sigma=0\), for instance, \(f^{(n-1)}\) is constant.

\subsection{The endpoint and the interior}

For \(\sigma\ge\sigma_n\), one common perfect spline maximizes every
intermediate derivative at \(1\) \cite{KarlinEnd,Pinkus}. At
\(\sigma_n\) it is \(T_n\). Its number of knots grows without bound
as \(\sigma\) increases. Karlin's conjecture \cite[p.~423]{Karlin} concerns
the location of the global maximum of \(m_{n,k}(\,\cdot\,,\sigma)\).
We use Shadrin's formulation \cite[Conjecture~1.1]{Sh}.

The function \(m_{n,k}(\,\cdot\,,\sigma)\) can have interior local maxima.
Shadrin \cite[Theorem~A(ii)]{Old} used the endpoint equality attributed
there to Zvyagintsev \cite{Zv}. He later identified a gap in
Zvyagintsev's proof \cite{Letter}.

The cases \(n=2,3,4\) were known for
all \(\sigma\) \cite[p.~1]{Sh}. For \(n=2\) see Landau \cite{Landau}
and Chui and Smith \cite{CS}, and for \(n=3\) see Sato \cite{Sato}
and Zvyagintsev and Lepin \cite{ZL}. For \(n=4\), Zvyagintsev
\cite{Zv4} treated \(\sigma\le\sigma_n\) and Naidenov \cite{N4}
treated \(\sigma>\sigma_n\).
For general \(n\), Eriksson \cite{Eriksson} proved the conjecture for
\(\sigma_n\cos^{2n}(\pi/(2n))\le\sigma\le\sigma_n\).
Shadrin \cite{Published} settled the full polynomial range
\(0\le\sigma\le\sigma_n\). See also \cite[\S8.3]{Balazard}.

Above \(\sigma_n\), Shadrin \cite{Sozopol} announced results for
almost all orders through \(n=20\). His preprint
\cite[Theorems 1.4 and 1.5, \S12]{Sh} states the endpoint equality
for \(k=1,2\) whenever \(k<n\), for \(k\le n-2\) when \(n=5,6\),
for \(k\le n-3\) when \(7\le n\le9\) and for \(k\le6\) when \(n=10,11\).
In 2016 Shadrin \cite{Talk} announced an outline of a proof for the
finite interval without specifying the parameter range.
Skorokhodov \cite[preprint, p.~2, (3)]{Skorokhodov} subsequently
described the general case as open. We know of no published proof
for all orders and all \(\sigma>\sigma_n\).

\subsection{Normalization and proof of Theorem A}\label{main:proof}

For \(L>0\), let \(\mathcal U_n(L)\) consist of the real functions
on \([0,L]\) with \(f^{(n-1)}\) absolutely continuous and
\(\|f\|_\infty,\|f^{(n)}\|_\infty\le1\). We call these functions
\emph{admissible}. Write
\[
 m_k(t;L)=\sup_{f\in\mathcal U_n(L)}|f^{(k)}(t)|,\qquad
 M_k(L)=m_k(L;L),\qquad q=n-k .
\]
For \(\sigma\ge\sigma_n\), the substitution \(t=\sigma^{1/n}(x+1)\)
takes \(\mathcal F_{n,\sigma}\) onto \(\mathcal U_n(L)\) with
\(L=2\sigma^{1/n}\) and multiplies the \(k\)th derivative by
\(\sigma^{-k/n}\). Put \(s_n=\sigma_n^{1/n}\) and
\(D_k=T_n^{(k)}(1)/s_n^k\). At the critical length \(2s_n\) the
sharp constant is \(D_k\) \cite{Eriksson,Sh}. Thus for \(L\ge2s_n\),
\[
       M_k(2s_n)=D_k,\qquad
       \|f^{(k)}\|_\infty\le D_k\quad(f\in\mathcal U_n(L)).
\]
Indeed, every point lies in a subinterval of length \(2s_n\).
Restriction also shows that \(M_k(L)\) is nonincreasing in \(L\).
The difficulty on a longer interval is that the endpoint bound
\(M_k(L)\) can itself be smaller than \(D_k\).

On a fixed interval, \(\mathcal U_n(L)\) is compact in \(C^{n-1}\).
Taylor's formula bounds the integral remainder and its derivatives
through order \(n-1\). Evaluating at \(n\) distinct points bounds
the polynomial coefficients. The \((n-1)\)st derivatives are uniformly
Lipschitz with constant one, a bound preserved under passage to the limit.

\paragraph{Two comparisons.}
At distance \(d\) from the right endpoint the gap tends to
zero with \(d\). We start with a formula
\[
 f^{(k)}(L)=\sum_i\mu_i f(z_i)+\int_0^L K(v)f^{(n)}(v)\,dv
\]
in which the endpoint spline maximizes every term. We keep its knots
and contacts fixed and differentiate at \(L-d\) instead. For \(k\ge2\) and small \(d\) the nodal weights and the kernel on \([0,L-d)\) do not increase in modulus. On \((L-d,L)\) the endpoint kernel has leading
term \((L-v)^{q-1}/(q-1)!\), while the new kernel is
\(O_n((L-v)^{n-1})\). This saves at least \(d^q/q!-O_n(d^n)\)
in the bound (Proposition~\ref{du:collar}).

Farther inside, we follow Shadrin \cite[after Theorem~1.5]{Sh}
in comparing interior extrema with a lower bound at the endpoint.
For \(k\le n-2\) we can use
stationarity at such a maximum. We compare with a polynomial stationary
at the same point, or average by divided differences. The latter
argument also works for the Lipschitz derivative of order \(n-1\).

\begin{proof}[Proof of Theorem A]
Shadrin's theorem \cite{Published,Sh} gives the result below
\(\sigma_n\). Let \(L\ge2s_n\). If strictness fails at an interior
point, compactness gives a function whose \(k\)th derivative there
has modulus at least \(M_k(L)\). Neither endpoint can give a larger
value, so \(|f^{(k)}|\) attains its maximum in the interior.
The test $f(t)=(t/L)^k$ shows that the maximum is positive.
For $k\le n-2$ it is therefore stationary.

The following five comparisons exclude such a maximum, including at
lengths where the number of knots changes.
\[
\begin{array}{llll}
\toprule
 n&\text{Orders}&\text{Method}&\text{Proposition}\\ \midrule
 n\ge2 & n-1,\ n-2\text{ if positive} &\text{Divided differences}& \ref{du:top}\\
 n=4\text{ or }n\ge35 & n-3 &\text{Cubic comparison}&\ref{du:third}\\
 5\le n\le34 &1\le k\le n-3&\text{One spline per degree}&\ref{fi:prop}\\
 n\ge35 & 1\le k\le11&\text{Two displaced extrema}&\ref{fx:prop}\\
 n\ge35 &12\le k\le n-4&\text{Averaged trace extremizer}&\ref{bd:range}\\ \bottomrule
\end{array}
\]
\end{proof}

For \(n\ge35\), Section~\ref{fx:sec} treats the first eleven orders
together by bounding polynomials in \(1225/n^2\) on \([0,1]\).
Appendix~\ref{app:knots} gives the tables for Sections~\ref{fi:sec} and~\ref{fx:sec}
and links to the verification programs.

\subsection{Consequences}

How much is lost by moving inside the interval? Proposition~\ref{du:collar}
gives a bound near the endpoint. For \(n\ge35\) and \(12\le k\le n-4\),
Proposition~\ref{bd:range} gives one at every depth. Substituting
Lemma~\ref{wi:lower} into \eqref{bd:deficit} makes it independent of \(L\).

The supplement gives uniform estimates for the two highest orders and
for points near an endpoint where the next derivative is small.

The sign argument in Section~\ref{du:section} also determines the equality
conditions for every order at once. If one derivative nearly attains
its maximum at \(L\), how close are the higher derivatives to theirs? For example, for fixed \(L\ge2s_n\), as \(\varepsilon\downarrow0\),
\[
 \sup_{\substack{f\in\mathcal U_n(L)\\ M_{n-2}(L)-f^{(n-2)}(L)\le\varepsilon}}
       \big(M_{n-1}(L)-f^{(n-1)}(L)\big)
       \sim 2\sqrt{\varepsilon}\qquad(n\ge3).
\]
Theorem~\ref{st:body} describes the joint limiting deficits by moments
of densities bounded by one. Theorem~\ref{st:second} gives the second
term and measures how far the endpoint spline falls short at nearby
points.

How long do the constants \(M_k(L)\) retain their critical values
\(D_k\)? For \(n\ge4\) they all leave this interval of constancy together.
For \(n=4\) that length is about \(1.00402\) times the critical
length, and the first loss is quartic. Section~\ref{exit:section}
gives the exact transition and the leading term for every \(n\ge4\).
We close by asking when the far endpoint affects the exponential
growth rate as \(k/n\to\alpha\in(0,1)\).

\section{Moving the endpoint formula into the interval}\label{du:section}

The endpoint formula combines values at contacts of the extremal
spline with an integral against \(f^{(n)}\). Moving the evaluation
point to \(x=L-d\) can leave several contacts to its right.
We shall see that a bound on the sum of their relative distances
\((z_i-x)/d\) controls all the new differentiation weights at once.

\subsection{Contacts and interpolation}

Write \(m=n-1\) and assume \(n\ge3\), \(L\ge2s_n\) unless otherwise stated.
A perfect spline \(P\) of degree \(n\) is a \(C^{n-1}\) piecewise
polynomial whose \(n\)th derivative alternates between \(1\) and
\(-1\) on consecutive pieces. A \emph{contact} is a point where
\(|P|=1\). We call \(L\) a
\emph{spline threshold} if some admissible perfect spline with \(\ell\)
knots has \(n+\ell+1\) alternating contacts.

\begin{lemma}\label{du:geometry}
For \(n\ge3\) and \(L\ge2s_n\) there is a perfect spline \(P\in\mathcal U_n(L)\) with \(\ell\ge0\) knots
\(0<\eta_1<\cdots<\eta_\ell<L\), positive \(n\)th derivative on
its last piece, and \(N=n+\ell\) retained alternating contacts
\[
  0\le z_0<\cdots<z_{N-1}=L,\qquad P(z_i)=(-1)^{N-1-i}.
\]
At a threshold we omit the left endpoint from the full list of
\(N+1\) contacts. In either case
\begin{equation}\label{du:cuts}
             z_{i-1}<\eta_i<z_{i+n-1}\qquad (1\le i\le\ell).
\end{equation}
\end{lemma}

\begin{proof}
We spell out the existence result we use from Karlin \cite{Karlin},
in the form given by Pinkus \cite[Theorems 2.3--2.4, Proposition 2.3
and the normalization after Theorem 2.4, p.~40]{Pinkus}.
Write \(\sigma_r^{\rm P}\) for Pinkus's threshold on \([0,1]\).
The map \(g\mapsto g(\,\cdot\,/L)\) divides the highest derivative
by \(L^n\). Thus \(L_r=(\sigma_r^{\rm P})^{1/n}\) and
\(2s_n=L_0<L_1<\cdots\to\infty\).
At \(L_r\) the equioscillating spline has \(r\) knots and
\(n+r+1\) alternating contacts. At \(L_0\) this spline is \(T_n\) after
a change of variable.

If \(L_r<L<L_{r+1}\), there is an admissible perfect spline
with \(\ell=r+1\) knots and \(N=n+r+1\) alternating contacts.
Pinkus's normalization gives \(P(L)=1\) and \(P^{(n)}=1\) on
the last piece. If the last listed contact precedes \(L\),
it has the same sign as \(P(L)\) and can be replaced by \(L\).
The opposite sign would give \(N+1\) alternating contacts,
forcing a threshold.

At a threshold take the spline with \(N+1\) alternating contacts.
On any closed subinterval with \(r\) knots in its interior, \(P'\)
has at most \(m+r\) distinct zeros. This follows by repeated Rolle
up to the continuous piecewise linear derivative \(P^{(n-1)}\),
whose slopes are nonzero. Every interior contact is a zero of \(P'\).
Thus both endpoints occur and the interior contacts exhaust the
zero bound. Choose the sign so that \(P(L)=1\). Then \(P'(L)>0\).
A negative last \(n\)th derivative would yield another zero of \(P'\)
upon polynomial continuation to the right, contradicting the same
bound. Discard the leftmost contact.

For either list, if \(\eta_i\le z_{i-1}\), the \(N-i\) interior
contacts \(z_{i-1},\ldots,z_{N-2}\) give zeros of \(P'\) in
\([\eta_i,L]\), where the bound is \(m+\ell-i=N-i-1\).
For \(i=\ell\) the upper inequality in \eqref{du:cuts} is \(\eta_\ell<L\).
For \(i<\ell\), if \(\eta_i\ge z_{i+n-1}\), the \(i+n-1\) interior
contacts \(z_1,\ldots,z_{i+n-1}\) give zeros in \([0,\eta_i]\),
where the bound is \(m+i-1=i+n-2\). A zero at the cut counts
on the closed interval, whereas the cut contributes no interior knot.
\end{proof}

Let \(I\) denote interpolation at the retained contacts by \(C^{m-1}\)
splines of degree at most \(m\) with the same knots on \([z_0,L]\).
When \(\ell=0\) the last piece is all of \([z_0,L]\).
This space has dimension \(m+1+\ell=N\). The Schoenberg--Whitney
inequalities \eqref{du:cuts} give uniqueness \cite{SW}. We give the zero count below because we also
need its equality case. Write \(Ih=\sum_i h(z_i)G_i\), so
\(G_i(z_j)=\delta_{ij}\), and put
\[
 F_v(t)=\frac{(t-v)_+^m}{m!},\qquad H_v=F_v-I F_v,\qquad
 \mu_{i,k}=G_i^{(k)}(L),\quad K_k(v)=H_v^{(k)}(L).
\]
Here \(a_+=\max(a,0)\). For \(v\le z_0\), \(H_v\) vanishes on the
interpolation interval by polynomial reproduction. The same is true
for \(v=\eta_i\), since \(F_{\eta_i}\) is in the spline space.
For \(z_0\le x\le L\) strictly to the right of every knot and
\(1\le k\le m\), Taylor's integral formula gives
\begin{equation}\label{du:formula}
 f^{(k)}(x)=\sum_i G_i^{(k)}(x) f(z_i)
                  +\int_0^L H_v^{(k)}(x) f^{(n)}(v)\,dv .
\end{equation}
Indeed the difference between differentiation at \(x\) and
differentiation of the interpolant annihilates the Taylor polynomial.
At \(x=L\) derivatives are from the left. In an integral the value
at the single point \(v=x\) is immaterial.

\subsection{Signs and roots on the last piece}

There are two reasons to count zeros. For the extremal spline \(P\),
the terms of \eqref{du:formula} must have the same sign at \(L\).
To control them at \(L-d\), we also need to know which factors of
the last polynomial piece can change sign between the two points.

For a polynomial \(R\) let \(V(R,t)\) count sign changes in the
list \(R(t),R'(t),\ldots,R^{(m)}(t)\), omitting zeros. We follow this
count as \(t\) increases. A \emph{run} will mean a maximal string
of consecutive pieces whose polynomials are all nonzero. A zero piece
vanishes identically. We call a knot separating a run from a zero
piece an anchor. A pure power at \(a\) is a multiple of \((t-a)^m\).
For the spline version of the Budan--Fourier count see also
\cite[Theorem 5.2]{Pinkus}.

\begin{lemma}\label{du:variation}
Along a run the number of zeros counted with multiplicity plus
the final variation is at most the initial variation plus the
number of knots crossed. At a knot inside the run the multiplicity
is the order of the first nonvanishing common derivative, or \(m\)
if all common derivatives vanish.

At a domain endpoint continue the polynomial just beyond the
endpoint so as to count a zero there. At either end adjoining a
zero piece, exclude the separating knot from both counts and take
the variation from within the run. The initial variation just
after a zero piece is zero.
\end{lemma}

\begin{proof}
Within a piece the assertion is the polynomial Budan--Fourier
inequality. To see it directly, at a zero block in the list followed
by a nonzero derivative, Taylor expansion gives alternating signs
backwards from that derivative on the left and its own sign
throughout the block on the right. An initial block therefore
costs its length in variations. An internal block cannot increase
the count, even allowing for the edge at its lower end.

At a knot the same reasoning applies through the last nonzero common
derivative. Above it the right-hand list adds at most one change,
since all the remaining nonzero entries just to the right have the
same sign. It adds none if the next piece has degree below \(m\).
If all common derivatives vanish, the two pieces are pure powers
about the knot and the variation falls from \(m\) to zero.
A run following a zero piece also starts with a pure power.
\end{proof}

\paragraph{Unisolvence.}
Suppose a spline vanishes at all the nodes.
A nonzero run from \(z_0\) to \(L\) would require \(N\) zeros and
allow only \(m+\ell\). One from \(\eta_i\) to \(L\) has at least
\(\ell+1-i\) roots strictly after the anchor by \eqref{du:cuts}
and only \(\ell-i\) knots there.

A run ending at \(\eta_j\) before a zero piece has final variation
\(m\), since the last piece is a pure power about \(\eta_j\). If
it starts at \(z_0\), the \(j\) prescribed zeros and \(j-1\)
interior knots would give \(j+m\le m+j-1\). If it starts at
\(\eta_i\), put \(r=j-i\). Now the initial variation is zero.
By \eqref{du:cuts}, the nodes from \(z_{i+m}\) through \(z_{j-1}\)
lie strictly between the anchors whenever this list is nonempty.
With \(r-1\) intervening knots, Lemma~\ref{du:variation} would give
\(\max(0,r-m)+m\le r-1\). Both cases are impossible. The polynomials
and truncated powers span a space of dimension \(m+1+\ell=N\),
so interpolation is unique.

For example, at the critical length with \(n=3\), the retained nodes
in Chebyshev coordinates are \(-1/2,1/2,1\). The last cardinal
polynomial is \((4t^2-1)/3\). Its two prescribed roots account for
its full degree. At spline thresholds Schoenberg and Cavaretta
\cite[pp.~305--306, (34)--(45)]{SC} used spline interpolation and
the signs of the weights and the Peano kernel at the endpoint.
To move inward we also need the factorization \eqref{du:factor}.

\begin{lemma}\label{du:signs}
For any ordered nodes ending at \(z_{N-1}=L\) and knots satisfying
\eqref{du:cuts}, the endpoint weights for \(1\le k\le m\) satisfy
\begin{equation}\label{du:orient}
 (-1)^{N-1-i}\mu_{i,k}\ge0,\qquad
 (-1)^{\#\{j:\eta_j>v\}}K_k(v)\ge0\quad (0<v<L).
\end{equation}
Moreover, let \(R\) be the polynomial on the final piece of
\(G_i\) or \(H_v\), and let \(a\) be the left end of this piece,
including \(v\) as a knot for \(H_v\) if \(z_0<v<L\).
Either \(R=0\), or up to a sign
\begin{equation}\label{du:factor}
        R(t)=B(t-a)\prod_{z_j\in Z}(t-z_j),
\end{equation}
where \(Z\) consists of the prescribed contact zeros strictly
after \(a\) and \(B\) has nonnegative coefficients. In the nonzero
case \(R\) has degree \(m\) and all \(R^{(j)}(L)\), \(1\le j\le m\),
are nonzero and have the same sign.
\end{lemma}

\begin{proof}
Consider a nonzero final piece. We first show that the prescribed
roots on its run use the entire bound in Lemma~\ref{du:variation}.
For \(G_i\) this run must contain \(z_i\). Otherwise setting
all the preceding pieces to zero would give a nonzero null
interpolant. If the run starts at \(z_0\), its \(N-1=m+\ell\)
prescribed roots give equality. If it starts at \(\eta_s\), at least
\(\ell+1-s\) nodes follow the anchor by \eqref{du:cuts}. Only
\(z_i\) can fail to be a root. This leaves \(\ell-s\) roots for
\(\ell-s\) knots.

For \(H_v\) we may suppose \(z_0<v<L\) and \(v\) is distinct from
the old knots. Now the run must contain \(v\), possibly as its
initial knot. Otherwise the run alone would be a null interpolant
on the old knots. A run from \(z_0\) has \(N\) prescribed roots
and \(\ell+1\) knots. One from \(\eta_s<v\) has at least
\(\ell+1-s\) later nodes and exactly that many later knots. If
the run begins at \(v\) with \(j\) old knots below it, \(j=\ell\)
is impossible. The node \(L>v\) would give a root, although no knots
remain and Lemma~\ref{du:variation} allows no roots. For \(j<\ell\) we have
\(v<\eta_{j+1}<z_{j+n}\), so there are at least \(\ell-j\) later
nodes and at most \(\ell-j\) roots. These arguments permit a
node to coincide with a knot.

In every case the prescribed roots exhaust the bound in
Lemma~\ref{du:variation}. Each is simple and there are no others
on the run, apart from an initial anchor. Equality requires all
\(m\) initial variations when the run starts at \(z_0\). A run
starting at an anchor begins with a pure power. In either case every
piece has degree \(m\), since a drop in degree would forfeit the
possible increase in variation at that knot.

Stop the count just to the right of \(a\). All knots have been
passed and all prescribed zeros except the \(\#Z\) final ones have
been counted, including any at \(a\) that is not an initial anchor.
At most \(\#Z\) sign changes remain in the derivative list, hence
in the coefficients of \(R(a+u)\). Removing each factor \(u-(z_j-a)\) costs at least one sign
change, by the elementary factor step in Descartes's rule of signs.
The quotient has no sign changes, which proves \eqref{du:factor}.

Choose the sign of \(R\) to give positive leading coefficient.
Then \(R^{(j)}(L)>0\) for \(1\le j\le m\). Indeed, expanding the
highest monomial of \(B\) times the displayed factors in powers
of \(t-L\) gives positive coefficients in those orders, since at
most one factor vanishes at \(L\).

For \(G_i\), start from the value one at \(z_i\) and cross the
\(N-1-i\) subsequent simple roots, including \(L\) if present.
By \eqref{du:factor} the sign just beyond \(L\) is that of
the leading coefficient. This gives the first sign in \eqref{du:orient}.

For \(H_v\), the continuous piecewise affine function
\(H_v^{(m-1)}\) has nonzero slopes throughout the run. If it starts
at \(z_0\), Rolle's theorem applied \(m-1\) times gives at least
\(\ell+2\) distinct interior zeros, one per affine piece. If the
run starts later, the starting zero persists through all these
differentiations. Rolle between it and the subsequent zeros
preserves their number strictly after the anchor, again giving one
zero per piece including the first at the anchor. A shared zero would use two pieces,
leaving too few for the remaining distinct zeros.
Thus the slopes alternate. Their jump at \(v\) is \(+1\), so
the slope immediately to its right is positive, also when the run
begins there. This gives the asserted final sign.
\end{proof}

In \eqref{du:formula} at \(L\) all terms now have the maximizing
sign for \(f=P\). In particular
\begin{equation}\label{du:price}
       M_k(L)=P^{(k)}(L)=
       \sum_i|\mu_{i,k}|+\int_0^L |K_k(v)|\,dv .
\end{equation}
The simultaneous endpoint extremality is classical
\cite[p.~60, paragraph following Theorem 6.2]{Pinkus}.
The factorization \eqref{du:factor} lets us move the point of
differentiation. It will also show that every maximizer of one signed
endpoint derivative maximizes them all (Lemma~\ref{exit:common}).

\subsection{Spacing of the contacts}

\begin{lemma}\label{du:pack}
Let \(n\ge2\) and \(L\ge2s_n\). Suppose \(g\in\mathcal U_n(L)\) takes alternating values of
modulus one at \(L=x_0>x_1>\cdots>x_r\ge L-2s_n\). Then \(r\le n\)
and
\[
   L-x_i\ \ge\ s_n\bigl(1-\cos(i\pi/n)\bigr),\qquad 0\le i\le r .
\]
\end{lemma}

\begin{proof}
Take \(g(L)=1\) by changing sign. Suppose the comparison fails at
some \(1\le i\le\min(r,n)\). Compress the Chebyshev polynomial
towards \(L\) by a factor \(\lambda>1\) so close to one that its extrema
\[
 t_j=L-\frac{s_n}{\lambda}(1-\cos(j\pi/n))
\]
satisfy \(t_i<x_i\). Avoid the finitely many choices making an
element of \(\{x_1,\ldots,x_i\}\) coincide with an extremum. Now put
\[
 Q(t)=(1+\varepsilon(L-t))\,T_n(1+\lambda(t-L)/s_n).
\]
For small \(\varepsilon>0\), we have \(|Q(x_j)|<1\) for
\(1\le j\le i\) and \(Q^{(n)}>1\) throughout the window, since
at \(\varepsilon=0\) the last derivative is \(\lambda^n\).
On the ordered list \(x_1,\ldots,x_i,t_i,t_{i+1},\ldots,t_n\),
the signs of \(g-Q\) strictly alternate. This gives \(n\) distinct
zeros in the gaps and there is one more at \(L\). Rolle's theorem
contradicts strict decrease of \((g-Q)^{(n-1)}\), which follows
by absolute continuity. If \(r>n\), the comparison at \(i=n\)
would already fail.
\end{proof}

\subsection{Comparison of the two differentiation formulas}

Put \(x=L-d\). If the segment \([x,L)\) contains no knot, the same
polynomial represents \(H_v\) at \(x\) and \(L\) whenever \(v<x\).
For \(v>x\), the term \(F_v\) in \(H_v=F_v-IF_v\) vanishes near \(x\).
The resulting loss on \((x,L)\) will give the strict inequality.

\begin{proposition}\label{du:collar}
For \(n\ge3\), \(1\le k<n\), \(q=n-k\) and \(L\ge2s_n\), suppose
\begin{equation}\label{du:depth}
 0<d\le2s_n,\qquad
 \arccos(1-d/s_n)\le\frac{3\pi(k-1)}{4n},\qquad
 d^kD_k<\frac{(n-1)!}{(q-1)!}.
\end{equation}
Every admissible \(f\) satisfies
\begin{equation}\label{du:gain}
  |f^{(k)}(L-d)|\le M_k(L)-\frac{d^q}{q!}+
                         D_k\frac{d^n}{n!}<M_k(L).
\end{equation}
For \(k=1\) the angular condition permits no positive depth.
For any \(k\) it may be replaced, using Lemma~\ref{du:geometry}, by
\[
       x=L-d\ge z_0,\qquad
       \sum_{z_i>x}\frac{z_i-x}{d}\le\frac{k+1}{2}.
\]
\end{proposition}

\begin{proof}
Let \(\theta=\arccos(1-d/s_n)\).
Under the angular hypothesis the segment \([x,L]\) contains at
most \(1+\lfloor n\theta/\pi\rfloor<n\) retained contacts by
Lemma~\ref{du:pack}, so \(x>z_0\). Compare their relative positions
with the Chebyshev values and bound the decreasing sum after its
first term by an integral. This gives
\[
 \sum_{z_i>x}\frac{z_i-x}{d}
 \le 1+\frac n\pi\int_0^\theta
                 \frac{\cos t-\cos\theta}{1-\cos\theta}\,dt
 \le 1+\frac{2n\theta}{3\pi}\le\frac{k+1}{2}.
\]
The middle inequality follows from
\(3\sin\theta\le\theta(2+\cos\theta)\), by differentiation.

We next show that \(x\) lies beyond the last knot. The endpoint
weights sum to zero by reproduction of constants. Their positive
mass is at most \(M_k(L)/2\le D_k/2\), by \eqref{du:price} and
restriction to the critical window. For \(x\le v<L\) put
\(u=L-v\) and \(W(v)=\sum_i|\mu_{i,k}|F_v(z_i)\). Then
\begin{align}
 K_k(v)-W(v)
   &=\frac{u^{q-1}}{(q-1)!}-2\sum_{\mu_{i,k}>0}\mu_{i,k}F_v(z_i)
       \notag\\
   &\ge\frac{u^{q-1}}{(q-1)!}-D_k\frac{u^{n-1}}{(n-1)!}>0.
                                                        \label{du:last}
\end{align}
Since \(K_k\) vanishes at the knots, none lies in \([x,L)\).

To compare the formulas at \(x\) and \(L\), take a cardinal \(G_i\)
or a residual \(H_v\) with \(v<x\). Both evaluation points now lie
in the last piece of this spline. In \eqref{du:factor} set
\(t=x+dy\) and choose the sign with nonnegative quotient. The
quotient and the factors from roots at or before \(x\) have
nonnegative coefficients in \(y\). Thus the polynomial is a
nonnegative combination of terms
\[
                y^h\prod_{i=1}^p (y-b_i),\qquad
         0<b_i\le1,\qquad \sum_i b_i\le(k+1)/2 .
\]
We compare the \(k\)th Taylor coefficients at zero and one. Put \(a=h+p\) and \(j=a-k\). For \(j<0\) both coefficients
vanish, and for \(j=0\) they agree. For \(j>0\), write each factor as
\((1-b_i)y+b_i(y-1)\). Choose \(y-1\) with probability \(b_i\)
and \(y\) otherwise, independently for each factor.
If \(S\) counts the choices of \(y-1\), the term is
\(\mathbb E[y^{a-S}(y-1)^S]\). Its \(k\)th Taylor coefficients
at zero and one have respective absolute values
\[
      \mathbb E\binom Sj,\qquad \mathbb E\binom{a-S}j .
\]
Indeed at zero we choose \(j\) constant factors from the \(S\)
copies of \(y-1\), always with sign \((-1)^j\). At one we choose
them from the other \(a-S\) factors, with positive sign. With \(b=\mathbb ES\), the
first expectation is the elementary symmetric function of degree
\(j\) in the \(b_i\), bounded by \(b^j/j!\). For the second,
extend \(\binom yj\) by zero on \(y\le j-1\) and by the falling
factorial divided by \(j!\) above this point. This function is
convex since the polynomial has nonnegative coefficients in
\(y-j+1\). Jensen's inequality gives
\[
     \mathbb E\binom{a-S}j
     \ge \binom{a-b}j\ge\frac{(k+1-b)^j}{j!}
     \ge\frac{b^j}{j!}.
\]
Summing the comparisons and undoing the common scale gives
\[
  |G_i^{(k)}(x)|\le|\mu_{i,k}|,\qquad
  |H_v^{(k)}(x)|\le |K_k(v)|\quad(v<x).
\]
For \(v>x\), \(F_v\) vanishes near \(x\), so the cardinal estimate gives
\(|H_v^{(k)}(x)|\le W(v)\). Thus \eqref{du:formula} costs at least
\(\int_x^L(K_k(v)-W(v))\,dv\) less than the endpoint bound
\eqref{du:price}. Integrating \eqref{du:last} gives \eqref{du:gain}.
\end{proof}

\section{The two highest orders}\label{du:topsection}

For the two highest orders we can keep the endpoint weights unchanged.
A polynomial of degree at most \(n-1\) has constant \((n-1)\)st derivative.
Its derivative of order \(n-2\) is affine, so translating the evaluation
point costs only a multiple of the derivative that vanishes at a
stationary point.

\begin{proposition}\label{du:top}
Let \(n\ge2\), \(1\le k<n\), \(q=n-k\in\{1,2\}\) and \(L\ge2s_n\).
Then \(m_k(x;L)<M_k(L)\) for \(0<x<L\).
\end{proposition}

\begin{proof}
Write \(s=s_n\), \(E=M_k(L)\). By Section~\ref{main:proof} and
reflection we need only consider an interior maximum of \(|f^{(k)}|\)
at \(x=L-d\), \(0<d\le L/2\). For \(q=2\) we can assume
\(f^{(k+1)}(x)=0\). We impose no such condition for \(q=1\). First,
\begin{equation}\label{du:compact}
 \frac{b^q}{q!}\le E\le\frac{s^q}{q!},\qquad
           b=(2n!)^{1/n}=s\,2^{-1+2/n}.
\end{equation}
For the lower bound take \(f(t)=-1+(t-L+b)_+^n/n!\).
In fact \(f^{(n-q)}(L)=b^q/q!\) for every \(1\le q<n\).
For the upper bound use the critical window and the two leading
terms of \(T_n\), giving \(D_{n-1}=s\) and
\(D_{n-2}=s^2(1/2-1/(4(n-1)))\) when \(n\ge3\).

\medskip
\noindent\emph{Keeping the endpoint weights.}
There is a signed measure \(\mu\) on \([0,L]\) satisfying
\[
 \int p\,d\mu=p^{(k)}(L)\quad(\deg p<n),\qquad
 P_\mu(v)=\int\frac{(t-v)_+^{n-1}}{(n-1)!}\,d\mu(t),
\]
\[
 E=\|\mu\|_{\mathrm{TV}}+\int_0^L
         \big|(L-v)^{q-1}-P_\mu(v)\big|\,dv.
\]
For \(n\ge3\) use \eqref{du:price} with
\(\mu=\sum_i\mu_{i,k}\delta_{z_i}\). For \(n=2\) take
\(\mu=(\delta_L-\delta_{L-2})/2\). Then
\(P_\mu(v)=\min\{1,(L-v)/2\}\), so the two terms are both one
and \(E=2\) by \eqref{du:compact}.

At \(x\) use the functional
\[
 J(f)=
 \begin{cases}
 f^{(n-1)}(x),&q=1,\\
 f^{(n-2)}(x)+d f^{(n-1)}(x),&q=2.
 \end{cases}
\]
It agrees with the endpoint functional on the same polynomials.
Its Taylor integral has the same density \((L-v)^{q-1}\) before
\(x\) and zero density after \(x\). Hence
\[
 E-|J(f)|\ge\int_0^d
 \left(\big|t^{q-1}-P_\mu(L-t)\big|-\big|P_\mu(L-t)\big|\right)dt.
\]
The positive part of \(\mu\) has mass at most \(E/2\) since
\(\mu\) annihilates constants. Thus, with \(a=(s/2)n^{-1/k}\),
\[
       2P_\mu(L-t)\le\frac{s^q t^{n-1}}{q!(n-1)!}
                      =t^{q-1}(t/a)^k.
\]
The integrand is at least \(t^{q-1}(1-(t/a)^k)\) up to \(a\)
and at least \(-t^{q-1}\) thereafter. The integral is positive for
\(0<d\le a\), and for \(d>a\) is at least
\(\big((2-q/n)a^q-d^q\big)/q\).
This excludes every
\[
    0<d<\gamma_q s,\qquad
    \gamma_q=\tfrac12(2-q/n)^{1/q}n^{-1/(n-q)}.
\]

\medskip
\noindent\emph{Averaging away from the endpoint.}
For \(0<u\le1\) put \(c=L-\max(d,us)\). The interval with
center \(c\) and radius \(us\) lies in \([0,L]\). Take its
\(k+1\) nodes \(t_i=c+us\cos(i\pi/k)\), \(0\le i\le k\), and
let \(Y=\sum_i U_it_i\), where the weights are uniform on the
simplex \(U_i\ge0,\ \sum_i U_i=1\). Then
\begin{equation}\label{du:average}
 \left|\mathbb E f^{(k)}(Y)\right|
   =\left|k!\,[t_0,\ldots,t_k] f\right|
   \le\frac{2^{k-1}k!}{(us)^k},\qquad
 \operatorname{Var}(Y)=u^2s^2v_k,
 \quad
 v_k=\begin{cases}1/3,&k=1,\\1/(2(k+1)),& k\ge2.\end{cases}
\end{equation}
The first equality is the Genocchi--Hermite formula
\cite[p.~64, (52)]{deBoor}. To see it, integrate first in the weight
on \(t_k\), holding \(U_1,\ldots,U_{k-1}\) fixed and assigning the
balance to \(t_0\). The fundamental theorem of calculus gives the
divided difference recursion after division by \(k!\). The inequality
follows since the alternating coefficients of this formula attain
their norm on \(T_k((t-c)/(us))\). The mean is \(c\). For the variance
use \(\mathbb E U_i U_j=(1+\mathbf 1_{i=j})/((k+1)(k+2))\)
by simplex integration, and
\(\sum_{i=0}^k\cos^2(i\pi/k)=(k+2)/2\) for \(k\ge2\).

Now \(|f^{(k)}(Y)-f^{(k)}(x)|\le |Y-x|^q/q!\) by the highest
derivative bound and, for \(q=2\), stationarity. For \(d\ge\gamma_q s\)
we use the second moment of \(Y-x\), applying Cauchy--Schwarz if
\(q=1\). With \(u\) as in the table this gives
\begin{equation}\label{du:averagebound}
 \frac{|f^{(k)}(x)|}{s^q}
 \le \frac{k!}{2^q n!\,u^k}
       +\frac{\big((u-\gamma_q)_+^2+u^2v_k\big)^{q/2}}{q!}
 <\frac{2^{-q+2q/n}}{q!}\le \frac{E}{s^q}.
\end{equation}
Here \(g\le\gamma_q\). The sum in \eqref{du:averagebound} is at
most \(B_q\), which is strictly smaller than the endpoint lower bound
from \eqref{du:compact} in the last column.
\[
\begin{array}{ccccc@{\qquad}l}
 \toprule
 q&n&u&g\le\gamma_q&B_q&\text{lower bound for }E/s^q\\ \midrule
 1&2&3/4&3/8&11/12&1\\
 1&3&3/4&12/25&3/4&2^{-1/3}\\
 1&4&1&11/20&7/10&2^{-1/2}\\
 1&5&1&3/5&5/8&2^{-3/5}\\
 1&6\text{--}7&1&5/8&3/5&2^{-5/7}\\
 1&\ge8&1&2/3&23/48&1/2\\ \midrule
 2&3&1/2&0&1/4&2^{-5/3}\\
 2&4\text{--}6&3/4&3/10&19/100&2^{-7/3}\\
 2&7\text{--}13&17/20&7/16&5/33&2^{-3+4/13}\\
 2&\ge14&1&68/125&623/5000&1/8\\ \bottomrule
\end{array}
\]
For each \(q\), \(\gamma_q\) increases with \(n\) since
\(\log n/(n-q)\) decreases. Thus the \(g\) column follows by raising
to the power \(q(n-q)\) at the first integer of each row.
For \(B_q\), substitute \(g\) and the first integer, with two details
for \(q=2\). In the range \(4\le n\le6\) the first term decreases
by the adjacent ratio \((4/3)(n-1)/(n+1)\). In \(7\le n\le13\)
use \((20/17)^{11}<6\) and bound it by \(6/168\). In the last row
\(1/728+(57/125)^2/2+1/52<623/5000\).
The last two columns compare by positive integer powers.

We have excluded every positive absolute interior maximum at least
\(E\), since for \(q=2\) such a maximum is stationary.
By compactness as in Section~\ref{main:proof}, these strict bounds exclude equality at any interior point.
\end{proof}

\section{The comparison on a critical interval}\label{st:section}

Let \(x=L-d\) be a proposed interior maximum point of \(|f^{(k)}|\)
with \(0<d\le L/2\), after reflection if necessary. Use the interval
\([L-2s_n,L]\) if \(d\le s_n\), and the interval of length \(2s_n\)
centered at \(x\) otherwise. Pull \(f\) back by the increasing affine
map from \([-1,1]\) onto this interval. The resulting function \(u\)
and the coordinate \(t\) of \(x\) satisfy
\[
  \|u\|_\infty\le1,\qquad \|u^{(n)}\|_\infty\le \sigma_n,
  \qquad t=\max(0,1-d/s_n).
\]
The quantity to compare with \(M_k(L)/D_k\) is
\(|u^{(k)}(t)|/T_n^{(k)}(1)\). For \(d>0\) and \(k\le n-2\), a nonzero
absolute maximum implies \(u^{(k+1)}(t)=0\). This is the only use
of the maximizing property of the point in the following test.

\begin{lemma}[Shadrin's comparison {\cite[Lemma 2.3]{Sh}}]\label{st:trial}
Suppose \(1\le k\le n-2\), \(-1<t<1\) and
\(u\in\mathcal F_{n,\sigma_n}\) satisfies \(u^{(k+1)}(t)=0\). If a polynomial \(p\) of
degree \(n\) has \(n\) successive alternating values of modulus at
least one in \([-1,1]\), \(|p^{(n)}|\ge\sigma_n\), and
\(p^{(k+1)}(t)=0\), then \(|u^{(k)}(t)|\le |p^{(k)}(t)|\).
\end{lemma}

\begin{proof}
We include the zero count for absolutely continuous penultimate
derivatives. If the bound fails, choose \(|\gamma|<1\) so
\(h=p-\gamma u\) has \(h^{(k)}(t)=h^{(k+1)}(t)=0\).
Taking successive differences and applying the mean value theorem
gives \(n-k\) ordered samples of \(h^{(k)}\) with strictly alternating
signs. Add \(\eta(x-t)\) to \(h^{(k)}(x)\), preserving all these signs.
Since $h^{(k)}(x)=o(|x-t|)$, at points sufficiently close on either side of \(t\) the added term
determines the sign. Choose the sign of \(\eta\) so that the new sign
on the side of a nearest old sample opposes that sample's sign.
Inserting the two points adds two sign changes, also when \(t\)
is outside the list. Thus the perturbed function has at least
\(n-k+1\) distinct zeros. After \(n-k-1\) differentiations we get
two zeros of a strictly monotone function, since \(h^{(n)}\) has
constant strict sign almost everywhere.
\end{proof}

\subsection{Translating the test polynomial}\label{st:translation}
Write \(A=T_n^{(k)},\ B=A'\) and let \(\omega\) be the largest zero
of \(B\). For \(k\le n-3\) write \(\Delta_k\) for the largest gap
between consecutive zeros of \(B\) and put
\[
 \tau_k=\max_{B(z)=0}|A(z)|/A(1),\qquad
 C_k=\tau_k(1-\Delta_k/2)^{-k}.
\]
The maximum in \(\tau_k\) is attained at \(\omega\). Indeed, the
differentiated Chebyshev equation gives, for \(Y=T_n^{(j)}\),
\(1\le j<n\),
\begin{equation}\label{st:energy}
 \frac{d}{dt}\left(Y^2+\frac{1-t^2}{n^2-j^2}(Y')^2\right)
   =\frac{4jt}{n^2-j^2}(Y')^2 .
\end{equation}
Use monotonicity for \(t\ge0\) and parity.

For \(0\le t\le\omega\) the normalized stationary value is at most
\(C_k\). Indeed, put \(\lambda=(1-\Delta_k/2)^{-1}\). There is a zero
\(z\) within \(\lambda-1\) of \(\lambda t\). Use the nearest zero if
\(\lambda t\le\omega\) and use \(\omega\) otherwise. The image of
\([-1,1]\) under \(x\mapsto\lambda(x-t)+z\) contains \([-1,1]\).
Apply Lemma~\ref{st:trial} to \(T_n\) composed with that map.
This is the stationary version of the gap estimate in
\cite[Lemma 7.3]{Sh}.

For \(t>\omega\) choose \(0\le b\le1-\cos(\pi/n)\) with \(y=t-b\ge
\omega\). At \(y=\omega\) use \(T_n(x-b)\). For \(y>\omega\) use
\[
 p(x)=T_n(x-b)-\frac{B(y)}{B'(y)}T_n'(x-b).
\]
The quotient is positive. The left endpoint and the \(n-1\) interior
extrema of \(T_n\) remain in the argument interval. At the left endpoint
the correction increases the modulus. Thus the normalized bound is
\begin{equation}\label{st:cost}
  V_k(y)=\frac{B(y)^2/B'(y)-A(y)}{A(1)}.
\end{equation}
It is positive and increasing on \([\omega,1]\). At \(\omega\) this
follows for the sign from interlacing, and to the right the derivative
of the numerator is \(-B(B'/B)'/(B'/B)^2>0\), since \(B\) has only
real roots. The freedom to translate before testing will let us use
a single rational evaluation for the whole outer region.

\subsection{The cubic case}\label{du:cubicsection}

\begin{proposition}\label{du:third}
Suppose \(L\ge2s_n\), \(k=n-3\), and either \(n=4\) or \(n\ge35\).
Then \(m_k(x;L)<M_k(L)\) for \(0<x<L\).
\end{proposition}

\begin{proof}
Suppose \(f^{(k+1)}(L-d)=0\) with \(0<d\le L/2\).
Put \(s=s_n\), \(x=L-d\), \(t=(1-d/s)_+\) and
\(\lambda=3/(2(n-1))\). The two leading terms of \(T_n\) give
\(T_n^{(k)}(y)/s^n=(y^3-\lambda y)/6\).
Thus \(\omega=\sqrt{\lambda/3}\). For \(t>\omega\) and any
translation \(y\) allowed in \eqref{st:cost}, substitution gives
\begin{equation}\label{du:cubic}
 \frac{|f^{(k)}(x)|}{s^3}\le
 \frac16\left(\frac{y^3}{2}+\frac{\lambda^2}{6y}\right).
\end{equation}

First let \(n\ge35\). For \(q=3\) the test function
following \eqref{du:compact} gives
\(M_k(L)/s^3\ge 2^{-3+6/n}/6>1/48\).
For \(d\le 2s/5\) use Proposition~\ref{du:collar}.
The angular bound holds since \(\arccos(3/5)<\pi/2\le
3\pi(n-4)/(4n)\), and
\[
 \frac{2 d^{n-3}D_{n-3}}{(n-1)!}
 \le \frac{4n}{3}(4/5)^{n-3}<1
\]
by substitution at \(35\) and monotonicity. For the remaining
points \(t\le3/5\). For \(t>\omega\) take \(y=t\) in \eqref{du:cubic}.
Its right-hand side increases on \([\omega,3/5]\), since
\(9y^4\ge\lambda^2\). At \(3/5\) with \(\lambda=3/68\)
it is less than \(1/48\). If \(t\le\omega\), apply
\eqref{du:average} at \(u=1\). On this window
\(|f^{(k+2)}|\le s\) by the critical bound for order \(n-1\).
Taylor's formula at the stationary point yields
\[
 \frac{|f^{(k)}(x)|}{s^3}
 \le\frac1{8n(n-1)(n-2)}
       +\frac{t^2}{2}+\frac1{4(n-2)}
 \le\frac1{8n(n-1)(n-2)}
       +\frac1{4(n-1)}+\frac1{4(n-2)}<\frac1{48}.
\]

For \(n=4\), \(\omega=1/\sqrt6\) and \(\Delta_1=2\omega\).
Up to \(\omega\) the gap estimate gives
\(C_1=2/[3(\sqrt6-1)]<1/2\). For \(t>\omega\) use
\(y=\min(t,1/\sqrt2)\) in \eqref{st:cost}, giving
\(V_1(y)\le\sqrt2/3<1/2\). Both bounds are in units of \(D_1\).
For the same test function the endpoint derivative is
\(b^3/6=D_1/\sqrt2>D_1/2\).
Stationarity and compactness as in Proposition~\ref{du:top}
complete the proof.
\end{proof}

\section{Endpoint splines for \texorpdfstring{\(5\le n\le34\)}{5 to 34}}\label{fi:sec}

\begin{proposition}\label{fi:prop}
For \(5\le n\le34,\ 1\le k\le n-3\) and \(L\ge2s_n\), we have
\(m_k(x;L)<M_k(L)\) for \(0<x<L\).
\end{proposition}
\begin{proof}
For each \(n\) we construct a single admissible function whose
endpoint values suffice for all \(n-3\) orders. Its parameters
are given in Appendix~\ref{app:knots}.

\paragraph{Interior bounds.}
Use the window in Section~\ref{st:section}. Put
\[
 r=\begin{cases}0& k=1,\\ 3k^2/(10n^2)& k\ge2,\end{cases}
 \qquad b=\frac{47}{10n^2},\qquad y_*=1-r-b .
\]
When \(k\ge2\), Proposition~\ref{du:collar} treats \(0<d\le r s_n\).
Indeed \(1-\cos(3\pi(k-1)/(4n))\ge 9(k-1)^2/(8n^2)\)
by concavity of the sine on \([0,\pi/2]\). For \(k\ge3\) this
exceeds \(r\). For \(k=2\) use \(1-\cos z\ge z^2/2-z^4/24\)
at \(z=3\pi/(4n)\). The remaining test is
\begin{equation}\label{fi:condition}
 r^k A(1)<(n-1)!/(q-1)!,\qquad A=T_n^{(k)},\quad q=n-k .
\end{equation}
This is one of the rational checks below.
For \(d>r s_n\) we have \(t\le 1-r\). The same fourth-degree
cosine bound gives \(b<1-\cos(\pi/n)\) for \(n\ge5\).
If \(t>\omega\), translate the trial to \(y=\max(\omega,t-b)\).
By Section~\ref{st:translation} the bound for a stationary value,
in units of \(D_k\), is thus at most
\[
 \max\{C_k,V\},\qquad
 V=\begin{cases}V_k(y_*)& y_*>\omega,\\0&y_*\le\omega.\end{cases}
\]
The bound \(C_k\) includes the value at \(\omega\). For \(k=1\)
we have \(r=0\), so the comparison covers every positive depth.

\paragraph{Endpoint values.}
Let \(m\) be the number of switches of \(F^{(n)}\) in the
construction below. For \(0=b_0<b_1=1<b_2<\cdots<b_m<c\), put
\[
  F(x)=-x_+^n+2\sum_{i=1}^m(-1)^{i-1}(x-b_i)_+^n,\qquad
  F_j(x)=-x^j+2\sum_{i=1}^m(-1)^{i-1}(x-b_i)^j .
\]
The second expression will only be used for \(x>b_m\).
For the given row we verify \(l\le F\le h\) on \((-\infty,c]\)
and put \(W=h-l\). Since \(|F^{(n)}|\le n!\) almost everywhere,
\[
  f(t)=\frac{2F(c+(W/(2n!))^{1/n}(t-L))-h-l}{W}
\]
is admissible. Since \(q=n-k\), we have \(F^{(k)}(c)=n!F_q(c)/q!\).
Differentiating the rescaled function and using the successive
derivative ratios of \(T_n\) at one gives
\[
 f^{(k)}(L)=\left(\frac{2n!}{W}\right)^{q/n}\frac{F_q(c)}{q!},
 \qquad D_k=\frac{s_n^q}{q!}P_q,\qquad
 P_q=\prod_{i=1}^q\frac{2n-2i+1}{2n-i}.
\]
Thus
\begin{equation}\label{fi:jet}
 \frac{|f^{(k)}(L)|}{D_k}=J,\qquad
 J^n=\frac{(|F_q(c)|/P_q)^n}{(2^{n-2}W)^q}.
\end{equation}

For \(5\le n\le9\) there is one switch. The minimum occurs at
\(R=(1-2^{-1/(n-1)})^{-1}\), with \(F(R)=-R^{n-1}\).
The table gives \(1<U<c\) with
\(2(U-1)^{n-1}>U^{n-1}\) and \(2(c-1)^n<c^n\).
Hence \(l=-U^{n-1},\ h=0\) suffice.

For the other rows, \(F'\) changes sign at most \(m\) times.
Indeed a primitive starting at zero cannot have more sign changes
than its integrand. Integrate up to its first nonzero sample and
then between each consecutive pair of alternating samples.
The integrals have the signs of the later samples.
Apply this argument \(n-1\) times to \(F^{(n)}\).
The table gives \(m\) disjoint brackets \([a_i,a_i+\delta]\)
in \((b_m,c)\), with \(\delta=10^{-5}\). For each \(a=a_i\)
we check opposite signs of \(F_{n-1}\) at the ends, starting
with a change from negative to positive, and
\[
 l<F_n(a)-H(a)\le F_n(a)+H(a)<h,\qquad
 H(a)=\sum_{j=1}^n\binom nj |F_{n-j}(a)|\delta^j .
\]
Taylor's formula bounds the whole bracket. Checking \(l<F_n(c)<h\)
finishes the range test since further stationary points cannot change monotonicity and \(0\in[l,h]\).

\paragraph{Rational comparison.}
Construct \(T_n\) by \(T_0=1,\ T_1=x,\ T_{i+1}=2xT_i-T_{i-1}\).
Isolate the roots of \(B=A'\) in increasing order on the grid
\(10^{-8}\mathbb Z\) in \([-1,1]\). Starting with the linear
derivative of order \(n-1\), use the left ends of the previous
brackets and the endpoints as separators. Check opposite signs
on each interval and bisect in integer grid indices to adjacent
indices or an exact zero. The degree counts all roots. For
the resulting brackets \([u_i,v_i]\) put
\[
 C^*=
 \frac{\max_i |A(u_i)|+10^{-8}B(1)}{A(1)}
 \left(1-\tfrac12\max_i(v_{i+1}-u_i)\right)^{-k}.
\]
The derivative bound \(\|B\|_\infty=B(1)\) gives \(C_k\le C^*\).
The last root bracket decides which branch of \(V\) applies.
For each pair \((n,k)\) check \eqref{fi:condition} and the two tests
\[
              (C^*)^n<J^n,\qquad V^n<J^n .
\]
All tests hold for the 112 turning-point brackets and 495 pairs
\((n,k)\). The ratio \(\max\{C^*,V\}/J\) is less than \(0.725\)
and is largest at \((9,6)\). Thus every interior stationary maximum outside the
endpoint region is smaller than an admissible endpoint value.
Compactness gives the assertion.
\end{proof}

\section{The first eleven orders}\label{fx:sec}

\begin{proposition}\label{fx:prop}
Let \(n\ge35\), \(1\le k\le11\), \(L\ge 2s_n\) and \(f\in\mathcal U_n(L)\).
Every interior stationary value of \(f^{(k)}\) has absolute value
strictly below \(M_k(L)\).
\end{proposition}

To bound stationary values we move two points of a Chebyshev alternation.
To obtain a competing endpoint value, we compose a Chebyshev polynomial
of higher degree with a map of the half-line onto a bounded interval.
The main cost of this construction is the \(n\)th derivative. The factor
\(e^{-mt^3/10}\) controls growth off the real axis while preserving
the leading power of the degree \(m\) in each endpoint derivative.

Put \(\rho=0.35\), \(\gamma=0.767\), and set
\[
 B_k=
 \begin{cases}0.8\gamma^k& k\le10,\\0.04618& k=11,\end{cases}
 \qquad
 H_k(n)=
 \begin{cases}0.999& k\le10,\\1+40/n^2& k=11.\end{cases}
\]
We use \(D_k=T_n^{(k)}(1)/s_n^k\) as unit of comparison.
We shall prove
\begin{align}
 \frac{|f^{(k)}(x)|}{D_k}
   &< B_k\left(\frac{2(2n-k-1)}{n-k-1}\right)^{k/n}
    &&(0<x<L,\ f^{(k+1)}(x)=0), \label{fx:upper}\\
 \frac{M_k(L)}{D_k}
   &>\gamma^k\rho^{-k/n} H_k(n). \label{fx:lower}
\end{align}
To see that these suffice, multiply both bounds by \(\rho^{k/n}\).
For \(k\le10\) the upper bound divided by \(\gamma^k\) is at most
\(0.8(118\rho/24)^{10/35}<0.935\). Only \(k=11\) needs the extra term in \(H_k(n)\) for the smallest
degrees. In this case
\[
\begin{array}{rl}
 35\le n\le38:&
  0.04618(116\rho/23)^{11/35}<0.0553<0.0555<
   \gamma^{11}(1+40/38^2),\\
 n\ge39:&
  0.04618(132\rho/27)^{11/39}<0.0538<\gamma^{11}.
\end{array}
\]
We prove \eqref{fx:upper} in Section~\ref{fx:stationary}. The endpoint
construction in Section~\ref{fx:witness} gives \eqref{fx:lower}
once we bound a circle average in Section~\ref{fx:angular}.
All terminating decimals here denote exact rationals.

\subsection{The stationary comparison}\label{fx:stationary}

Use the critical interval of Section~\ref{st:section}, with the
stationary point at \(0\le t<1\).
Let \(\omega\) be the last zero of \(T_n^{(k+1)}\), \(\delta\) the largest
gap between its consecutive zeros and
\(\tau=|T_n^{(k)}(\omega)|/T_n^{(k)}(1)\).
Up to \(\omega\) we use the gap estimate. Near \(1\) we transport
an endpoint test to \(t\). Between these ranges we stretch the
Chebyshev polynomial by an additional factor \(1.15\), so we need
\begin{equation}\label{fx:smalltau}
                         1.15^k\tau<B_k .
\end{equation}
Since \(n\ge k+4\), the last bound of Naidenov, Nikolov and
Shadrin \cite[preprint, Theorem~1.2, (1.6)]{NNS} gives
\[
 \frac{1.15^k\tau}{B_k}\le
 \frac{3(1.15)^k}{(2k+1)(k+3)B_k}<0.939 .
\]
The last inequality follows by substitution for \(1\le k\le11\).
The largest right-hand side occurs at \(k=11\).

We next show \(\delta<1/10\) in the present range. Write \(u=1-y^2\).
The differentiated Chebyshev equation for
\(v(y)=u^{(2k+3)/4}T_n^{(k+1)}(y)\) becomes
\[
 v''+Qv=0,\qquad Q=\frac{A}{u}-\frac{B_*}{u^2},\qquad
 A=n^2-\tfrac14,\quad B_*=k(k+1)-\tfrac34 .
\]
Put \(C=A-B_*>32^2\). Since \(Q-C=(1-u)(Cu-B_*)/u^2\), if
\(1-\omega^2\le B_*/C\) then \(Q\le C\) on \((\omega,1)\).
The Dirichlet inequality gives \(1-\omega\ge\pi/\sqrt C\) by
integration against \(v\) there. The exponent of \(u\) is at least
\(5/4\), so the boundary term vanishes and the integrals converge.
But \(1-\omega\le1-\sqrt{1-B_*/C}\le 2B_*/(3C)<\pi/\sqrt C\), since
\(B_*<132\). Thus \(Q\ge C\) between the extreme zeros. Sturm comparison
gives \(\delta\le\pi/\sqrt C<1/10\).

By the gap argument in Section~\ref{st:translation}, the central
bound on \([0,\omega]\) in units of \(D_k\) is at most
\[
      (1-\delta/2)^{-k}\tau
       \le (20/19)^k\tau < B_k
                  \qquad\text{by \eqref{fx:smalltau}}.
\]

\paragraph{From an endpoint test to a test at \(t\).}
It remains to consider \(\omega\le t<1\). Put
\[
 r=k+1,\qquad
 \lambda=\left(\frac{2(2n-r)}{n-r}\right)^{1/n},
 \qquad t_*=2/\lambda-1 .
\]
We claim that for \eqref{fx:upper} it suffices to exhibit a polynomial
\(p\) of degree at most \(n\) taking \(n\) alternating values
\(1,-1,\ldots\) up to sign on \([-1,1]\), with
\[
         p^{(r)}(1)=0,\qquad |p^{(k)}(1)|< B_kT_n^{(k)}(1).
\]
For the Zolotarev polynomial, Shadrin \cite[Lemmas 5.2 and 6.1]{Sh}
gives the endpoint factor \(1/(k+1)\) and the normalized leading
coefficient bound \(\lambda^{-n}\). The former is smaller than \(B_k\)
for \(k\le6\), but insufficient for \(7\le k\le11\).
The latter bound follows from alternation and stationarity alone.

Indeed write \(\kappa=p^{(n)}/\sigma_n\). If \(|\kappa|<1\), the polynomial
\(p-\kappa T_n\) has degree at most \(n-1\) and alternates at the same
nodes with moduli at least \(1-|\kappa|\). Let \(l_i\) be the Lagrange
polynomials at those nodes. The signs of \(l_i^{(r)}(1)\) alternate,
since the monic numerators have all their roots at or to the left of
\(1\). Interpolating first \(p-\kappa T_n\) and then \(T_{n-1}\) gives
\[
 |\kappa|T_n^{(r)}(1)\ge(1-|\kappa|)\sum_i|l_i^{(r)}(1)|
                 \ge(1-|\kappa|)T_{n-1}^{(r)}(1).
\]
Hence, also trivially when \(|\kappa|\ge1\),
\[
 |\kappa|\ge\frac{(n-1)(n-r)}{2n(n-1)+r}\ge \lambda^{-n}.
\]
For \(t\ge t_*\) the argument of \(p(1+\lambda(x-t))\) covers
\([-1,1]\). Lemma~\ref{st:trial} now gives the bound
\(\lambda^k B_k\) in endpoint units, with strict inequality.

For \(\omega\le t<t_*\) use instead
\(T_n(\omega+1.15\lambda(x-t))\). At \(x=-1\) the argument is below \(-1\) since \(t\ge\omega\).
At \(x=1\) it reaches \(\cos(\pi/n)\) provided
\begin{equation}\label{fx:reach}
 n^2(\cos(\pi/n)-\omega)<2.3n^2(\lambda-1).
\end{equation}
The shorter interval \([-1,\cos(\pi/n)]\) contains \(n\)
consecutive extrema. The test gives \eqref{fx:upper} by \eqref{fx:smalltau}.

To prove \eqref{fx:reach} let \(X=n\arccos\omega\), the first
positive zero of \(Y(x)=\sin^r(x/n)T_n^{(r)}(\cos(x/n))\). We have
\[
 Y''+\left(1-\frac{r(r-1)}{n^2\sin^2(x/n)}\right)Y=0 .
\]
For fixed \(r\) the coefficient increases with \(n\) on the common
interval, since \(\sin u/u\) decreases on \((0,\pi)\). Hence \(X\) decreases. Indeed, the two solutions start
as positive multiples of \(x^r\). Their Wronskian vanishes at zero
and shows that the quotient of the larger-\(n\) solution by the
smaller-\(n\) solution decreases up to the first zero of either.
For fixed \(n\), \(X\) increases with \(r\) by interlacing.
At \(n=35\) the recurrence \(T_{i+1}=2xT_i-T_{i-1}\) gives
\(T_{35}^{(11)}(0.906)<0\) and \(T_{35}^{(12)}(0.891)<0\).
Both derivatives are positive to the right of their largest zeros.
The degree-four Taylor upper bound for cosine therefore gives
\(X<15.3\) for \(k\le10\) and \(X<16.5\) for \(k=11\).
Since \(n^2(1-\cos(\pi/n))>4.9\), the left side of
\eqref{fx:reach} is below \(112.145\) and \(131.225\), respectively.

On the right, put \(b=n\log\lambda>\log4>1.38\). Then
\(2.3n^2(\lambda-1)\ge1.15(2nb+b^2)>113\). For \(k=11\) the
function \(nb=n\log(4+24/(n-12))\) is increasing for \(n\ge35\)
by differentiation, so \(nb\ge35\log(116/23)>35\cdot1.61\).
This raises the lower bound to \(131.79\) and proves \eqref{fx:reach}.

\paragraph{Moving two alternation points.}
Shadrin \cite[proof of Lemma~5.4]{Sh} perturbs \(T_n\) by a multiple
of \((y+1)T_n'(y)\) and rescales a shorter interval. We allow
the two alternation nodes nearest \(1\) among the interior extrema of \(T_n\) to move. Write \(\varepsilon=n^{-2}\), \(z=n^2(y-1)\),
\(F(z)=T_n(1+\varepsilon z)\), and
\[
 U_v=n^2(\cos(v\pi/n)-1),\quad
 Z_h=n^2(\cos(t_h/n)-1),\qquad
 (t_1,t_2)=(7.25,7.95),\qquad v,h\in\{1,2\}.
\]
Replace \(U_1,U_2\) by \(Z_1,Z_2\). We need three free coefficients
for the two new values and stationarity at \(Z_1\). The \(n-2\) extrema
of indices \(3,\ldots,n\) keep their values for every polynomial
\[
 P(z)=F(z)+(2+\varepsilon z)
       \left(c F'(z)+b_1G_1(z)+b_2G_2(z)\right),
 \qquad G_v(z)=\frac{F'(z)}{z-U_v}.
\]
Indeed the quotients are polynomials, and the prefactor vanishes at
\(y=-1\). Choose the coefficients to give \(P(Z_1)=-1\),
\(P(Z_2)=1\), \(P^{(k+1)}(Z_1)=0\).
As \(2\pi<t_1<t_2<3\pi\), these are \(n\) ordered alternating
values on the shortened interval \(-1\le y\le 1+\varepsilon Z_1\).
Transport this interval affinely to \([-1,1]\), with \(Z_1\) at the
right endpoint.

For the calculation set
\[
 d_j=(2j-1)!!,\quad d_0=1,\qquad
 p_j=\prod_{i=0}^{j-1}(1-i^2\varepsilon),\quad
 a_{jh}=d_j F^{(j)}(Z_h),\quad
 g_{jhv}=d_j G_v^{(j)}(Z_h).
\]
Thus \(d_j F^{(j)}(0)=p_j\). Write \(R_{jh}\) for the row of coefficients
of \(c,b_1,b_2\) in \(d_jP^{(j)}(Z_h)\). Its first entry and its two
other entries, respectively, are
\[
 (2+\varepsilon Z_h)\frac{a_{j+1,h}}{2j+1}+\varepsilon j a_{jh},
 \qquad
 (2+\varepsilon Z_h)g_{jhv}
       +\varepsilon j(2j-1)g_{j-1,hv}\quad(v=1,2),
\]
where the last term is omitted for \(j=0\). Form the matrix \(A_0\)
with rows \(R_{01},R_{02},R_{k+1,1}\) and set
\[
 Y=(-1-a_{01},1-a_{02},-a_{k+1,1})^{\mathsf T},\quad
 \Delta=\det A_0,\qquad
 N=-\det\begin{pmatrix}A_0&Y\\R_{k1}&-a_{k1}\end{pmatrix}.
\]
Then \(d_kP^{(k)}(Z_1)=N/\Delta\) if \(\Delta\ne0\).
The affine change contributes \((1+\varepsilon Z_1/2)^k\) to the
ratio with \(T_n^{(k)}(1)\). Thus \eqref{fx:upper} follows from
\begin{equation}\label{fx:signs}
 -\Delta>1.6\cdot10^{-6},\qquad N>8.9\cdot10^{-8},\qquad
 B_k(-\Delta)p_k-N(1+\varepsilon Z_1/2)^k>3\cdot10^{-11}.
\end{equation}

The first two inequalities give invertibility and \(P^{(k)}(Z_1)<0\). The third bounds the modulus of the
rescaled derivative by \(B_k T_n^{(k)}(1)\).

\paragraph{Verification of \eqref{fx:signs}.}
The smallest margin occurs at \(k=11\). We use the same expansions
for all eleven orders.
For \(X=Z_h\) or \(U_v\), take \(w=t_h^2\) or \(v^2\pi^2\), respectively.
Taylor expansion with explicit remainder bounds gives
\begin{align*}
 X&=\sum_{r=0}^{8}\frac{(-w)^{r+1}\varepsilon^r}{(2r+2)!}
                     \ \pm 10^{-27},\\
 a_{jh}&=\sum_{r=0}^{26}
     \frac{d_j p_{j+r} Z_h^r}{d_{j+r}\,r!}\ \pm 10^{-21},\\
 g_{jhv}&=\sum_{r=0}^{26}
   \frac{d_j p_{j+r+2}}{d_{j+r+2}(j+r+1)!}
      \sum_{i=0}^{r}\frac{(j+i)!}{i!} Z_h^i U_v^{r-i}
                    \ \pm 10^{-21}.
\end{align*}
The last formula follows by integrating
\(t^j F^{(j+2)}((1-t)U_v+tZ_h)\) over \(0\le t\le1\).
The cosine remainder is at most \(8^{20}/(20!\,1225^9)\).
All arguments have modulus at most \(32\). In either derivative
expansion the tail is bounded by
\(32^{27}/(27!\,d_{27})\) times \(100/97\), by comparison with
the successive terms of the series at zero. Here \(0\le p_j\le1\)
for the actual integer \(n\), with \(p_j=0\) for \(j>n\).

For reproducibility let \(s=1225\varepsilon\in[0,1]\). Keep a polynomial
in \(s\) of degree at most ten and an absolute error \(r\).
Use \(9.86960440108935861883\) for \(\pi^2\) with error \(10^{-20}\)
(from the alternating series in Machin's formula). For a product of
\((U,r)\) and \((V,t)\), add to
\(r\|V\|_1+t\|U\|_1+rt\) the sum of absolute discarded coefficients
of \(UV\), where the norm sums absolute coefficients. Round retained
coefficients and rational constants down to multiples of \(10^{-125}\),
add the sum of rounding errors to the radius and round the radius up
on the same scale. Add radii for sums. Use successive products for
powers and the permutation expansion for determinants. For each
pair \((\sum c_i s^i,r)\) subtract the error radius from the least
Bernstein coefficient to obtain the lower bound
\[
        \min_{0\le i\le10}
        \sum_{j=0}^i c_j\frac{\binom{i}{j}}{\binom{10}{j}}-r.
\]
For the three expressions on the left of \eqref{fx:signs}, the
minima over \(1\le k\le11\), multiplied by \(10^{12}\) and rounded
down, are \(1639022,\ 89667,\ 31\). Appendix~\ref{app:knots} gives
the individual bounds. The polynomial bounds hold
throughout the auxiliary interval. Only its points \(s=1225/n^2\)
are needed for the derivative remainders.

\subsection{A common endpoint function}\label{fx:witness}

Take
\[
 R=\tfrac{11}{2},\qquad h=\tfrac12,\qquad
 \alpha=0.659,\qquad
 v(t)=\frac{2(e^{2t}-1)}{e^{2t}+R},\qquad
 W_m(t)=e^{-mt^3/10}T_m(1-v(t)).
\]
For \(t\ge0\) we have \(0\le v(t)<2\), hence \(|W_m(t)|\le1\).
We shall prove the circle estimate
\begin{equation}\label{fx:circle}
 \frac{1}{2\pi}\int_0^{2\pi}|W_m(t+h e^{i\theta})|\,d\theta
       <\frac{\rho}{2}e^{m\alpha}\qquad(t\ge0,\ m\ge106).
\end{equation}
The denominator of \(v\) has no zero on or inside these circles.
Maximizing \(m^2e^{-m\alpha/n}\) before rounding suggests the choice
\[
           m=\lfloor2n/\alpha\rfloor,\qquad
           b=e^{-m\alpha/n}\rho^{-1/n}.
\]
Then \(m\ge106\), and by Cauchy's formula
\(\|(W_m(b\,\cdot))^{(n)}\|_\infty\le 2^{n-1}n!=s_n^n\)
on the half-line. Thus \(W_m(bt/s_n)\) is admissible on \([0,L]\).
We evaluate at zero, using reflection for the opposite endpoint.

\paragraph{The derivatives at zero.}
Let
\[
 P_k(m)=(-13/8)^k d_k W_m^{(k)}(0),\qquad
 \xi=1-\frac{m\alpha}{2n}\in[0,0.3295/n).
\]
Since \(v'(0)=8/13\), \(P_k\) is monic of degree \(2k\). Its
coefficient at \(2k-1\) vanishes. Dividing the signed derivative by
\(D_k\) yields the lower bound
\[
 \frac{M_k(L)}{D_k}\ge
 \left(\frac{32}{13e^2\alpha^2}\right)^k
 \rho^{-k/n}\frac{[(1-\xi)e^\xi]^{2k}}{p_k}\frac{P_k(m)}{m^{2k}}.
\]
The base in parentheses exceeds \(\gamma\) by \(e<2.7183\).
To bound the remaining factors, compute the coefficients \(p_{ki}=[m^i]P_k(m)\) by the rules
\begin{align*}
 v'&=(8+18v-11v^2)/13,\qquad v(0)=0,\\
 P_k(m)&=(-13/8)^k d_k k!\,[t^k]\,
  \sum_{\ell=0}^{\lfloor k/3\rfloor}\frac{(-mt^3/10)^\ell}{\ell!}
  \sum_{j=0}^{k}\frac{(-v(t))^j}{j!\,d_j}
                   \prod_{i=0}^{j-1}(m^2-i^2).
\end{align*}
In the first rule compare coefficients through order \(k-1\).
Here \(3.006n\le m\le3.035n\) and \((1-\xi)e^\xi\ge1-\xi^2\).
For \(k\le10\), dropping the positive lower terms gives
\begin{align*}
 [(1-\xi)e^\xi]^{2k}\frac{P_k(m)}{m^{2k}}&\ge1-\mathcal C_k\varepsilon,\\
 \mathcal C_k&=2k(0.33)^2+
 \frac19\sum_{i=0}^{2k-2}\max(0,-p_{ki})\,106^{i+2-2k}.
\end{align*}
In increasing order of \(k\), upper bounds for \(\mathcal C_k\) are
\[
 0.218,\quad1.297,\quad4.96,\quad12.93,\quad26.93,\quad
 48.67,\quad79.90,\quad122.33,\quad177.74,\quad247.97 .
\]
Let \(S_k=\sum_{0\le i<k}i^2\) and \(\mathcal V_k=\sum_{0\le i<j<k}i^2j^2\).
Then
\[
 p_k\le1-S_k\varepsilon+\mathcal V_k\varepsilon^2,\qquad
 1-\mathcal C_k\varepsilon>0.999(1-S_k\varepsilon+\mathcal V_k\varepsilon^2).
\]
The first inequality is the two-term inclusion-exclusion bound.
For the second it suffices by concavity of the difference to insert
\(0\) and \(1/1225\).

For \(k=11\) the same recurrence gives
\[
 p_{11,20}=-11935/4,\qquad p_{11,19}=0,\qquad
 p_{11,18}=47265141/16,\qquad p_{11,17}>0 .
\]
The sum of \(\max(0,-p_{11,i})106^{i-18}\) for \(0\le i\le16\) is
less than \(109299\). Thus
\[
 \frac{P_{11}(m)}{m^{22}}\ge
 1-\frac{11935}{4m^2}+\frac{2840000}{m^4}.
\]
The right side lies between zero and one. Multiplying by
\([(1-\xi)e^\xi]^{22}\) costs at most \(22(0.3295)^2\varepsilon\).
The bounds on \(m/n\) now give
\[
 1-333\varepsilon+33450\varepsilon^2
   \ge(1+40\varepsilon)(1-385\varepsilon+61446\varepsilon^2)
   \ge(1+40\varepsilon)p_{11}
\]
as a lower comparison for the resulting product. Indeed
\(12-12596/1225-2457840/1225^2>0\).
This proves \eqref{fx:lower} subject to \eqref{fx:circle}.

\subsection{The circle estimate}\label{fx:angular}

For \(z=x+iy\) put \(Y=y^2\), \(s=e^{2x}\), \(c=\cos(2y)\),
\[
 U=|e^{2z}-1|,\qquad V=|e^{2z}+R|,\qquad
 H=\frac{U+R+1}{V},\qquad
 d=\frac{x^3-3xY}{10},\qquad \beta=\operatorname{arcosh} H-d .
\]
The quantity \(H\) is half the sum of the distances from \(1-v(z)\)
to the foci \(1,-1\). Thus the representation
\(T_m((w+w^{-1})/2)=(w^m+w^{-m})/2\), with
\(\log |w|=\operatorname{arcosh} H\), gives
\[
 |W_m(z)|\le\tfrac12 e^{m\beta}(1+e^{-2m\operatorname{arcosh} H}).
\]
We need the angular mean of \(e^{m(\beta-\alpha)}\) below \(0.35\),
with room for the second exponential. At \(m=106\) the largest
sector bound alone would give \(e^{106(.65841-.659)}>.93\).

\paragraph{Reduction to polynomial estimates.}
On the union of the circles, \(\beta\) increases with \(Y\) at
fixed \(x\), and decreases with \(x\) for \(x\ge h\) at fixed \(Y\).
For the first assertion \(H\) increases with \(Y\), and only \(x<0\)
requires a check on the damping term. There \(s>0.36\), \(U\le1\)
since \(s\le1<2c\), \(R\le V\le R+1\), and \(H<\sqrt2\).
Consequently
\[
 -\partial_c H=\frac{s}{UV}+\frac{Rs(U+R+1)}{V^3}>0.10,\qquad
 -\partial_Y c=\frac{\sin(2\sqrt Y)}{\sqrt Y}\ge\frac53.
\]
The resulting derivative of \(\operatorname{arcosh} H\) exceeds
\(1/6\), whereas \(3x/10\ge-0.15\).

For the second assertion, the derivative of \(H\) in \(s\) has the
sign of \(B-(s+Rc)U\), where \(B=c(s^2-R)+(R-1)s\). Now
\[
 (s+Rc)^2U^2-B^2
    =(1-c^2)s\{s^3-\tfrac{77}{4}s+2R^2c\}\ge0.
\]
Indeed \(c\ge\cos 1>0.54\) and
\((77/6)\sqrt{77/12}<2R^2(0.54)\). Finally \(\partial_x d\ge0\)
for \(x\ge h\). All bounds extend by continuity at exceptional points.

On the upper semicircle use \(j=20\tan(\theta/2)\), so
\(x=t+X(j)\), with \(X(j)=h(400-j^2)/(400+j^2)\) and
\(X(\infty)=-h\). For \(l\le j\le r\le20\), the preceding
monotonicities reduce an upper bound for \(\beta\) to
\[
 X(r)\le x\le h,\qquad Y=h^2-X(r)^2.
\]
For \(20\le l\le j\le r\), they reduce it to the two rows
\[
 \begin{array}{ll}
 X(r)\le x\le X(l), &Y=h^2-x^2,\\
 X(l)\le x\le h,    &Y=h^2-X(l)^2 .
 \end{array}
\]
For the first row use \(X(j)\le x\le0\), and for the second use
\(X(j)\le X(l)\le0\). This bounds every center \(t\ge0\) at once.

The sector endpoints, including both ends of each indicated progression,
are
\[
\begin{gathered}
\{0,2,\ldots,8\},\quad
 \{10,11,\ldots,40\},\quad
 \{44,48,\ldots,80\},\\
 \{90,100,\ldots,160\},\quad
 \{200,240,\ldots,400\},\quad\{\infty\}.
\end{gathered}
\]
The following array, read from left to right by rows, gives \(10^5 a\)
for an upper bound \(a\) on \(\beta\) in each successive sector.
For example, the first entry gives \(a=0.525\) on \([0,2]\).
The rows start at \(j=0,15,25,35,60,130\), respectively.
\[
\begingroup\setlength{\arraycolsep}{3pt}
\begin{array}{*{10}{r}}
52500&52500&52500&52500&52819&55732&58146&60109&61673&62894\\
63828&64525&65043&65378&65609&65749&65821&65841&65841&65825\\
65783&65726&65659&65588&65513&65439&65371&65305&65244&65190\\
65138&65094&65056&65019&64992&64966&64903&64895&64923&64962\\
65005&65049&65093&65136&65177&65267&65342&65403&65453&65494\\
65528&65556&65580&65645&65683&65706&65721&65731&65739&65772
\end{array}
\endgroup
\]

\paragraph{Checking the array.}
The first 15 sectors, ending at or before \(20\), require one
interval each. The other 45 require two each, for a total of 105.
On the indicated intervals define
\[
 s_\pm=\sum_{i=0}^{10}\frac{(2x)^i}{i!}\ \pm10^{-7},
 \qquad c_-=\sum_{i=0}^{5}\frac{(-4Y)^i}{(2i)!}.
\]
Since \(s_-\le s\le s_+\) and \(0<c_-\le c\),
\[
 U^2\le P=s_+^2-2c_-s_-+1,\qquad
 V^2\ge Q=s_-^2+2R c_-s_-+R^2 .
\]
Write \(C_8,S_7\) for the Taylor polynomials at zero of \(\cosh,\sinh\)
through degrees eight and seven. On these intervals
\(|x|\le1/2\) and \(0\le Y\le1/4\), so \(|d|\le0.025\).
Since \(0\le\sinh a-S_7(a)<10^{-6}\), Taylor's inequality gives
\[
 0<M=C_8(a)-2.5\cdot10^{-8}+S_7(a)d
        +\tfrac12 C_8(a-0.025)d^2\le\cosh(a+d).
\]
Set \(J=M^2 Q-P-(R+1)^2\) and \(K=J^2-4(R+1)^2P\).
For the \(105\) intervals above, the least Bernstein coefficients of
\(J,K\), taken in degrees \(32,64\), exceed \(8.2196\)
and \(0.00293\), respectively. They occur in the sectors \([400,\infty]\)
and \([38,39]\), respectively. To reproduce the two inequalities, on each interval
\([a_0,b_0]\) substitute \(x=a_0+(b_0-a_0)s\) and apply the coefficient
formula following \eqref{fx:signs}, with the indicated degrees and
zero radius. Thus \(H\le(\sqrt P+R+1)/\sqrt Q<M\), proving \(\beta<a\).

\paragraph{Summing the sectors.}
The fraction of the semicircle occupied by \([l,r]\) is
\(2\arctan(w)/\pi\), where \(w=20(r-l)/(400+lr)\) or
\(w=20/l\) at infinity. Bound this fraction above by
\(b_{lr}=(100/157)(w-w^3/3+w^5/5)\). With \(a\) from the array and
\(E_{14}(x)=\sum_{i=0}^{14} x^i/i!\), the integer sum
\[
 \sum_{[l,r]}
 \left\lceil\frac{10^6 b_{lr}}
 {E_{14}(106(\alpha-a))}\right\rceil
 =347392
\]
bounds \(10^6\) times the angular average of \(e^{m(\beta-\alpha)}\)
for all \(m\ge106\), by conjugation and \(a<\alpha\).
Where \(\operatorname{arcosh}H\ge1/2\) the second exponential in the
Chebyshev bound is at most \(e^{-m}\). Elsewhere
\(|W_m(z)|\le e^{0.525m}\), since \(d\ge-0.025\) throughout the tube.
The left side of \eqref{fx:circle} is therefore bounded by
\[
 \tfrac12 e^{m\alpha}
  \bigl(0.347392(1+e^{-m})+2 e^{-0.134m}\bigr)
     <\tfrac{\rho}{2} e^{m\alpha}.
\]
This proves \eqref{fx:circle} and finishes the proof of
Proposition~\ref{fx:prop}.

\section{An endpoint bound by averaging}\label{wi:section}

The remaining orders \(12\le k\le n-4\), \(n\ge35\), require a lower
bound for \(M_k(L)\) that holds however long the interval is.
On the half-line we know a sharp \(L^2\) trace inequality.
Averaging its extremal function over a short interval turns the two
\(L^2\) bounds into uniform bounds. The next derivative controls how
much of the endpoint value survives averaging.

Put \(\beta=\pi/(2n)\) and define the positive numbers \(c_j\) by
\begin{equation}\label{wi:ratio}
 c_0=1,\qquad
 \frac{c_{j+1}}{c_j}=\frac{\cos(j\beta)}{\sin((j+1)\beta)}
 \quad(0\le j<n).
\end{equation}
The ratios decrease and the ratios in opposite positions are
reciprocals. In particular \(c_{n-j}=c_j\).

\begin{lemma}\label{wi:lower}
For \(n\ge3\), \(L>0\) and \(1\le k\le n-2\),
\[
  M_k(L)\ \ge\ \frac{2}{3\sqrt{3\sqrt2}}\,c_{n-k}
     \ >\ \frac{c_{n-k}}{3.2}.
\]
The same lower bound holds for the supremum of \(|f^{(k)}(0)|\)
on \([0,\infty)\) with the two unit bounds and \(f^{(n-1)}\)
locally absolutely continuous.
\end{lemma}
\begin{proof}
Let \(E_j\) be the norm of evaluation of \(u^{(j)}(0)\) for the norm
\(\|u\|_H^2=\|u\|_2^2+\|u^{(n)}\|_2^2\) on the half-line.
Kalyabin's trace formula \cite{Kalyabin} reads
\begin{equation}\label{wi:energy}
  E_j^2=
  \frac{\cos(j\beta)\sin((j+1)\beta)}
       {\sin((2j+1)\beta)}c_jc_{j+1},
  \qquad 0\le j<n .
\end{equation}
We derive \eqref{wi:energy} below, since its representing function
will also give the half-line upper bound in Section~\ref{conclusion}.
The fraction lies between \(1/2\)
and \(1\), since the two summands in the addition formula for the
denominator differ by \(\sin\beta\).

Take a real unit vector \(u\) with \(u^{(k)}(0)=E_k\).
The shift \(u(\cdot+t)\) contracts the graph norm, so
\(|u^{(k+1)}(t)|\le E_{k+1}\) for \(t\ge0\). For \(a>0\) set
\[
   v(x)=\frac1{\sqrt a}\int_0^a u(x+t)\,dt .
\]
Cauchy--Schwarz gives both \(\|v\|_\infty\le1\) and
\(\|v^{(n)}\|_\infty\le1\). Optimizing the lower bound in \(a\) gives \(a=2E_k/(3E_{k+1})\) and
\[
 v^{(k)}(0)\ge\sqrt a\,(E_k-aE_{k+1}/2)
     =\frac23 E_k\sqrt{\frac{2E_k}{3E_{k+1}}}.
\]
Write \(x=c_{k+1}/c_k\). By \eqref{wi:energy} and the decreasing
ratios, \(E_k\ge c_k\sqrt{x/2}\) and \(E_{k+1}/E_k\le\sqrt2\,x\).
Substitution and reflection on \([0,L]\) prove the claim.
\end{proof}

\paragraph{The trace formula.}
Here is a derivation that also produces the vector used above.
For \(j<n\) put \(p=n-j\) and define
\[
  Q(z)=\prod_{l=0}^{n-1}(1+e^{i(n-1-2l)\beta}z)
       =\sum_{l=0}^n c_lz^l.
\]
Indeed shifting the factors gives
\(Q(e^{-2i\beta}z)(1+e^{i(n-1)\beta}z)
=Q(z)(1-e^{i(n-1)\beta}z)\), which yields \eqref{wi:ratio}.
The zeros are simple, in the open left half-plane, and
\(Q(z)Q(-z)=1+(-1)^nz^{2n}\).
Take the real decaying exponential sum \(\psi\) with Laplace transform
\[
  \widehat\psi(z)=\frac{\sum_{l=p}^n c_l z^{l-p}}{Q(z)}
       =z^{-p}-\frac{\sum_{l<p}c_l z^{l-p}}{Q(z)}.
\]
Its only nonzero initial derivative below order \(n\) is
\(\psi^{(p-1)}(0)=1\), by expansion at infinity. For
\(h=(-1)^{n+1}\psi^{(n)}\) one has \(h^{(n)}=\psi\) by the root
identity. Integration by parts gives
\(\langle f,h\rangle_H=(-1)^p f^{(j)}(0)\).
The formula holds first for smooth functions of compact support
on the closed half-line and then by density in \(W^{n,2}\).
Equivalently one may integrate on finite intervals and use decay
of the exponentials and local Sobolev bounds. Thus \(E_j^2=(-1)^p
h^{(j)}(0)\).

To compute it, extend \(c_l\) by zero off \([0,n]\).
The transform of \(\psi^{(n)}\) is
\(-z^n\sum_{l<p}c_l z^{l-p}/Q(z)\).
The coefficients of \(z^{-r}\) in \(z^n/Q(z)\) through \(r=n\)
are \((-1)^r c_r\), by reciprocity and the root identity.
Reading the coefficient of \(z^{-j-1}\) gives, for \(b=2j+1\),
\[
 E_j^2=\sum_{r=0}^{j}(-1)^{j-r}a_r,\qquad a_r=c_r c_{b-r}.
\]
For \(w_r=\cos(r\beta)\sin((b-r)\beta)/\sin(b\beta)\),
\eqref{wi:ratio} gives \(w_ra_r+w_{r-1}a_{r-1}=a_r\)
for \(\max(0,b-n)<r\le j\). At the first index \(r=\max(0,b-n)\) the weight is one.
The sum telescopes to \(w_ja_j\), as asserted.

\section{Orders between \texorpdfstring{\(12\) and \(n-4\)}{12 and n-4}}\label{bd:section}

\begin{proposition}\label{bd:range}
Suppose \(n\ge35\), \(12\le k\le n-4\) and \(L\ge2s_n\).
For every \(f\in\mathcal U_n(L)\),
\(\|f^{(k)}\|_\infty\le M_k(L)\).
More precisely, write \(\alpha=k/n,\ q=n-k\) and set
\begin{equation}\label{bd:depth}
 d_0=
 \begin{cases}
  \min(\alpha^2 n,.37k),&\alpha\le 3/4,\\
  .50k/(1+\alpha/2),&\alpha>3/4.
 \end{cases}
\end{equation}
If \(d=\min(x,L-x)>0\) and \(r=\min(d,d_0)\), then
\begin{equation}\label{bd:deficit}
 M_k(L)-|f^{(k)}(x)|
 \ge\min\left\{.15M_k(L),\,\frac{r^q}{q!}-D_k\frac{r^n}{n!}\right\}>0.
\end{equation}
\end{proposition}

Up to distance \(d_0\) we use the endpoint formula. Farther in,
we bound stationary values in modulus by \(.85M_k(L)\), using
\(M_k(L)>c_q/3.2\) from Lemma~\ref{wi:lower}. The two comparisons
overlap because a Chebyshev derivative loses much of its size before
it reaches its last critical point. We use \eqref{bd:trial} up to this
point and the cancellation in \eqref{bd:outside} beyond it.

\subsection{Two polynomials at a stationary point}

Use the critical interval of Section~\ref{st:section}, so the
coordinate of the point is \(t=\max(0,1-d/s_n)\). Write
\[
 T=T_n,\qquad A=T^{(k)},\qquad B_1=A',\qquad
 r_j=\frac{T^{(j+1)}(1)}{T^{(j)}(1)}=\frac{n^2-j^2}{2j+1}.
\]
Let \(\omega_j\) denote the largest zero of \(T^{(j+1)}\), and
put \(h=\min(k+1,q-1)/2\). Suppose that \(f^{(k+1)}(x)=0\)
and let \(V=|f^{(k)}(x)|\) in the original variable.
To avoid a large factor when \(k/n\) is small, we keep the
weight \(1-t\) on the next derivative in the estimate
\begin{equation}\label{bd:trial}
 \frac{V}{D_k}\le
 \frac{(1+1/h)|A(t)|+(1-t)|B_1(t)|/h}{A(1)}.
\end{equation}

If \(B_1(t)=0\), apply Lemma~\ref{st:trial} with \(T\).
Otherwise let \(v=(1-t)B_1'(t)/B_1(t)\).
When \(|v|\ge h\), use
\(T-\kappa T'\), where \(\kappa=B_1(t)/B_1'(t)\).
This polynomial keeps all the interior extrema of \(T\) as alternating
values. Add the value at \(-1\) for \(\kappa>0\), or at \(1\)
for \(\kappa<0\). Its \(n\)th derivative is unchanged and its
\((k+1)\)st derivative vanishes at \(t\). Since
\(|\kappa|\le(1-t)/h\), the lemma gives \eqref{bd:trial}.
When \(|v|<h\), put \(a=k+1-v\) and use
\[
 P(z)=\max\{1,a/(n-a)\}\bigl(T(z)-(z-1)T'(z)/a\bigr).
\]
Shadrin \cite[proof of Lemma~5.2]{Sh} takes \(a=k+1\) in the
parentheses to impose stationarity at \(1\). Here \(a,n-a\ge h\).
The right endpoint and the interior extrema
give \(n\) alternating values of modulus at least one, and the
absolute leading coefficient is at least that of \(T\).
Leibniz's formula gives \(P^{(k+1)}(t)=0\) and
\[
 |P^{(k)}(t)|\le
 \frac{|1-v|\,|A(t)|+(1-t)|B_1(t)|}{\min(a,n-a)}.
\]
This proves the claim.

For \(t>\omega_k\), the first polynomial applies regardless of \(v\).
With \(\phi=B_1'/B_1\), the increasing bound \eqref{st:cost}
without translation reads
\begin{equation}\label{bd:outside}
 \frac{V}{D_k}\le\frac{F(t)}{A(1)},\qquad
 F(t)=\frac{B_1(t)}{\phi(t)}-A(t).
\end{equation}

\subsection{The last critical point}\label{bd:last}

For the first two estimates \eqref{bd:tau} and \eqref{bd:airy}
take any \(1\le j\le n-2\). Write \(\theta_j=\arccos\omega_j\) and
\(\tau_j=|T^{(j)}(\omega_j)|/T^{(j)}(1)\).
By parity and interlacing, the largest zero \(\omega_j\) of
\(T^{(j+1)}\) is nonnegative, so \(\theta_j\le\pi/2\).
By \eqref{st:energy}, \(\tau_j\) is the largest critical modulus in
endpoint units. In particular \(|T^{(j)}(t)|\le\tau_j T^{(j)}(1)\)
for \(0\le t\le\omega_j\).

We use the following consequence of the exact formula of
Naidenov and Nikolov~\cite[preprint, Theorem~1.1]{NN},
\begin{equation}\label{bd:tau}
 \tau_j\sin^j\theta_j\le
 P_j:=(2j-1)!!\sqrt{\frac{n}{n-j}\frac{(n-j)!}{(n+j)!}} .
\end{equation}
We give a short proof of this inequality to track the normalization.
Write \(\Pi_m=\prod_{\ell=0}^{m-1}(n^2-\ell^2)\), with
\(\Pi_0=1\), and set
\[
 \mathcal W_m(\theta)=\frac{\sin^m\theta}{\sqrt{\Pi_m}}\,
 \left.\frac{d^m}{dz^m}e^{in\arccos z}\right|_{z=\cos\theta}.
\]
The modulus of \(\mathcal W_m\) is the Duffin--Schaeffer majorant
\cite{DS} multiplied by \(\sin^m\theta/\sqrt{\Pi_m}\), since
\(\sin(n\theta)=\sin\theta\,T_n'(\cos\theta)/n\).
See also \cite[preprint, Definition~4.1 and Lemma~4.2]{NNS}.
Differentiating the Chebyshev equation and the definition gives
\[
 \mathcal W_m''+(n^2-m(m-1)\csc^2\theta)\mathcal W_m=0,\qquad
 \sqrt{n^2-m^2}\,\mathcal W_{m+1}=m\cot\theta\,\mathcal W_m-\mathcal W_m'.
\]
This recurrence preserves \(\operatorname{Im}(\overline{\mathcal W_m}\mathcal W_m')=n\),
as direct substitution shows.
Further, \(H_m=|\mathcal W_m|^2\) satisfies
\[
 (n^2-m^2)(H_{m+1}-H_m)
 =\tfrac12 H_m''-m\cot\theta\,H_m'+m\csc^2\theta\,H_m .
\]
Each term on the right takes polynomials in \(\cot^2\theta\)
with nonnegative coefficients to polynomials of the same kind,
since \(d(\cot\theta)/d\theta=-(1+\cot^2\theta)\).
Thus \(H_m\ge1\), starting from \(H_0=1\).
At \(\theta_j\), \(\operatorname{Re} \mathcal W_{j+1}=0\).
The Wronskian identity therefore gives
\[
 |\operatorname{Re} \mathcal W_j(\theta_j)|
 =\frac{n}{\sqrt{n^2-j^2}\,|\mathcal W_{j+1}(\theta_j)|}
 \le\frac{n}{\sqrt{n^2-j^2}}.
\]
Using \(T^{(j)}(1)=\Pi_j/(2j-1)!!\) and
\(\Pi_{j+1}=n(n+j)!/(n-j-1)!\) proves \eqref{bd:tau}.

We will also need a finite lower bound on the angle.
For \(p=\sqrt{j(j+1)}\), \(a=p/n\),
\(c=\sqrt{1-a^2}\) and \(\lambda=2.3/2^{1/3}\), one has
\begin{equation}\label{bd:airy}
 \theta_j\ge\arcsin a+\delta,\qquad
 \delta=\frac{\lambda p^{1/3}}{n c^{1/3}} .
\end{equation}
To prove this, put \(\theta_0=\arcsin a\). The function
\[
 Z(\theta)=(\sin\theta)^{j+1}T^{(j+1)}(\cos\theta)
 \quad\text{satisfies}\quad
 Z''+QZ=0,\qquad Q=n^2-p^2/\sin^2\theta .
\]
The concave function \(Q\) lies below its tangent
\(S(\theta-\theta_0)\), with \(S=2n^2\cot\theta_0\).
The corresponding solution
\(U=\operatorname{Ai}(-S^{1/3}(\theta-\theta_0))\)
is positive up to \(\theta_0+2.3S^{-1/3}\)
by the first Airy zero~\cite[Table~9.9.1]{DLMF}.
Near zero \(Z'/Z\sim(j+1)/\theta\) while \(U'/U\) is bounded.
Thus \(Z'U-ZU'\) starts positive and has nonnegative derivative
until the first zero of either solution. Hence \(Z/U\) increases
there, proving \eqref{bd:airy}.

We return to \(n\ge35\) and \(12\le k\le n-4\).
The resulting bounds for the two ranges are
\begin{align}
 n\sin\theta_k &\ge k+1.2k^{1/3} &&(\alpha\le 3/4),\label{bd:sin1}\\
 n\sin\theta_j &\ge j+2 &&(\alpha>3/4,\ j=k,k+1).\label{bd:sin2}
\end{align}
Indeed, with \(w=(pc^2)^{1/3}\), \eqref{bd:airy} gives
\[
 n\sin\theta_j\ge
 p+\lambda w(1-\delta^2/6)-\lambda^2 a^2/(2w).
\]
For the first bound \(a<.765,\ c>.644,\ \delta<.19\).
Using \(a=p/n\) and \(n^{2/3}\ge35^{2/3}>10.69\), we find
that the gain over \(p\), divided by \(p^{1/3}\), is at least
\[
 1.825(.644)^{2/3}(1-.19^2/6)-
 \frac{1.826^2(.765)^{4/3}}{2(10.69)(.644)^{2/3}}>1.2.
\]
For the second, \(j\le n-3\) gives
\(w^3>(3/4)(5-6.25/n)\), whence \(w>1.53\) and
\(\delta=\lambda\sqrt{p/w}/n<.252\).
The gain exceeds \(1.67\), and \(p>j+.47\).

\subsection{The interval covered by the endpoint comparison}

Stirling's bounds give \(.735<s_n/n<.78\) for \(n\ge35\).
For the upper bound the correction to \(\log(2/e)\) is at most
\((\tfrac12\log(\pi n/2)+1/(12n))/n\), decreasing from \(n=35\).
We apply Proposition~\ref{du:collar} up to the distance
\(d_0\) of \eqref{bd:depth}.
Indeed \(d_0\le\alpha^2 n\) and
\[
 \frac{3\pi(k-1)}{4n}>2.09\alpha,\qquad
 s_n(1-\cos(2.09\alpha))\ge
 .735n\alpha^2(2.09^2/2-2.09^4/24)>\alpha^2 n.
\]
For the other hypothesis use the Chebyshev product to write
\[
 \frac{(n-1)!}{(q-1)!\,D_k}
 =\frac{q}{n}\frac{s_n^k(2k-1)!!}{\prod_{i=0}^{k-1}(n+i)} .
\]
The midpoint bound for \(\log t\) on \([0,2k]\) gives
\((2k-1)!!\ge(2k/e)^k\). Taking the arithmetic mean of
the \(k\) factors in the denominator, we obtain the lower bound
\[
 \left(\frac{(n-1)!}{(q-1)!\,D_k}\right)^{1/k}
 \ge\frac{4k}{e^2(1+\alpha/2)}(q/n)^{1/k}.
\]
For \(\alpha\le .5,\ .5<\alpha\le .65,\ .65<\alpha\le .75\),
use respectively \((q/n,k)\ge(.5,12),(.35,18),(.25,23)\)
componentwise. Each bound exceeds \(.37k\).
For the upper quarter use
\((q/n)^{1/k}\ge (4/35)^{1/31}\), since
\(\log(n/q)/(n-q)\) is the average of \(1/t\) on \([q,n]\).
This proves the distance assertion also in the last range.

\subsection{Rates for \texorpdfstring{\(0<\alpha\le 3/4\)}{0 < alpha <= 3/4}}

Here the two natural scales are the endpoint derivative of the
Chebyshev polynomial and the coefficient of the half-line example.
We compare them before estimating the two polynomials in
\eqref{bd:trial} and \eqref{bd:outside}.
For \(0<\alpha<1\) and \(g(t)=t\log t\), \(g(0)=0\), define
\begin{equation}\label{bd:rates}
 \begin{aligned}
 B(\alpha)&=\int_0^\alpha\log\cot(\pi t/2)\,dt,\\
 C(\alpha)&=g(1+\alpha)-g(1-\alpha)-\alpha\log(4\alpha),\\
 K(\alpha)&=\tfrac12[g(1+\alpha)-g(1-\alpha)]-\alpha\log 2,
 \qquad \Delta=C-B .
 \end{aligned}
\end{equation}
Here \(C\) measures the growth of \(D_k\), \(B\) that of our endpoint
lower bound. The decay \(K\) in the critical-value estimate must
compensate for their difference \(\Delta\).
Writing \(m=\min(k,q)\), we have
\begin{align}
 \log c_q &\ge nB(\alpha)-\tfrac12\log(2\pi m)-1/(12m),\label{bd:c}\\
 \log D_k &\le nC(\alpha)+J,\qquad
 J=-\tfrac12\log(2(1-\alpha^2))+\frac1{12k}
                  -\frac\alpha2\log(\pi n/2).\label{bd:D}
\end{align}
Indeed \(B(1-\alpha)=B(\alpha)\) by reflection and \(c_q=c_m\).
In \eqref{wi:ratio} sum \(\log\cos(\pi t/2)\) at left endpoints
and \(-\log(\sin(\pi t/2)/t)\) at right endpoints. Both sums
majorize the corresponding integrals multiplied by \(n\).
The remaining factor \(n^m/m!\) gives \eqref{bd:c} by Stirling.
For \eqref{bd:D} use
\[
 D_k=\frac{n^{2k}}{s_n^k(2k-1)!!}
     \prod_{i=0}^{k-1}(1-i^2/n^2).
\]
By concavity the log product is at most
\(n\int_0^\alpha\log(1-t^2)\,dt-\tfrac12\log(1-\alpha^2)\).
Apply Stirling's bounds to \((2k)!/(2^k k!)\) and \(s_n\).

The estimates for the two polynomials use different gains,
\begin{equation}\label{bd:gaps}
 \Delta<.0731\alpha(1-\alpha^2),\qquad
 K-\Delta>.24\alpha(1-\alpha^2).
\end{equation}
In fact these hold for \(0<\alpha<1\). To see this, expand
\(\Delta'=\log(e(1-\alpha^2)\tan(\pi\alpha/2)/(4\alpha))\)
by the sine and cosine products. Integration with
\(\Delta(0)=\Delta(1)=0\) gives
\[
 \frac{\Delta}{\alpha(1-\alpha^2)}
 =\sum_{\ell=1}^{\infty}
 \frac{a_\ell(1+\alpha^2+\cdots+\alpha^{2\ell-2})}
      {\ell(2\ell+1)},\qquad
 a_\ell=\sum_{i\ge1}\bigl((2i)^{-2\ell}-(2i+1)^{-2\ell}\bigr).
\]
Here \(0<a_\ell\le 2^{-2\ell}\), so the quotient increases
to \(-\Delta'(1)/2=(\log\pi-1)/2\).
For \(K\) the identical expansion has \(1/2\) in place of \(a_\ell\),
since \(K'=1-\log 2+\tfrac12\log(1-\alpha^2)\).
Before division, the integrated series converges at \(1\).
Thus the quotient for \(K-\Delta\) is increasing from
\(K'(0)-\Delta'(0)=\log(4/\pi)\). This proves \eqref{bd:gaps}.

\subsection{Stationary points up to the last critical point}

Assume \(0<\alpha\le3/4\) and \(0\le t\le\omega_k\).
Put \(u=k+1.2k^{1/3}\), \(U=u/k\) and \(\xi=\sqrt{1-(u/n)^2}\).
By \eqref{bd:sin1}, \(\xi\ge\omega_k\). By \eqref{bd:tau} and
Stirling's bounds,
\begin{equation}\label{bd:central}
 \tau_k\le P_k(n/u)^k\le
 \frac{\sqrt2\,e^{.01}}{(1-\alpha^2)^{1/4}} U^{-k} e^{-nK(\alpha)}.
\end{equation}
Here the error in the logarithm is at most
\(1/(24k)+1/(24q)<.01\), since \(q\ge9\).

To treat the next derivative we use the equation for \(Z\) with
\(j=k\), starting at the zero \(\theta_k\).
On \([\theta_k,\pi/2]\), \(Q>0\) is increasing, so
\(Z^2+(Z')^2/Q\) is decreasing. At the initial point the
Chebyshev equation gives
\[
 Z'(\theta_k)=(n^2-k^2)\sin^k\theta_k\, A(\omega_k).
\]
Consequently for \(\theta=\arccos t\),
\[
 \frac{|Z(\theta)|}{A(1)}
 \le \frac{n(1-\alpha^2)P_k}{\sqrt{1-k(k+1)/u^2}} .
\]
In returning to \(B_1\) the weight
\((1-t)(1-t^2)^{-(k+1)/2}\) is log-convex on \([0,\xi]\).
Its larger endpoint value is \((n/u)^{k-1}/(1+\xi)\),
since \(\xi>.5\) in the ranges below and
\(2(.75)^{(k-1)/2}<1\). Since
\(U^2-1-1/k\ge k^{-2/3}(2.4-k^{-1/3})\), \eqref{bd:trial} now yields
\begin{equation}\label{bd:central2}
 \frac{V}{D_k}\le P_k(n/u)^k(1.25+H k^{1/3}),\qquad
 H=\frac{(k/h)U^2(1-\alpha^2)}
 {(1+\xi)\sqrt{2.4-k^{-1/3}}}.
\end{equation}
In particular there is no factor \(n/k\) in this bound.

We give the numerical details of the comparison.
All terminating decimals in the estimates denote rationals.
For example, to verify the rounded bounds one may enclose powers
by raising to integer powers, use
\(3.141592<\pi<3.141593\), and compare logarithms. After extraction
of powers of two, use \(1\le z\le2\), \(v=(z-1)/(z+1)\) and
\[
 0\le\log z-2\sum_{i=0}^{15}\frac{v^{2i+1}}{2i+1}
 \le \frac{2v^{33}}{33(1-v^2)}.
\]
For a row
\(a<\alpha\le b\) of the table let \(m_0\) be the indicated lower
bound on \(k\), and write \(U_0=1+1.2m_0^{-2/3}\).
Use the bound
\[
 R_0=3.2\sqrt{2\pi m_0}\,
 \frac{\sqrt 2\,\exp(.02-J_0)}{(1-b^2)^{1/4}}\,
 U_0^{-m_0}\exp\{- .24(1-b^2)m_0\}
\]
with \(J\le-J_0\). The exponent \(.02\) includes the error \(.01\)
in \eqref{bd:central} and \(1/(12m)\le1/108\) in \eqref{bd:c}.
By \eqref{bd:c}--\eqref{bd:central},
\(D_k P_k(n/u)^k/M_k(L)\) is bounded by this expression with
\(k\) in place of \(m_0\) and \(U\) in place of \(U_0\).
This upper bound decreases even after multiplication by \(k^{1/3}\), since
\(k\log U\) increases and \(5/(6k)<.24(1-b^2)\).
\[
\begin{array}{ccrccrccc}
\toprule
a&b&m_0&J_0& \xi>& k/h\le &H<&R_0<&V/M_k(L)<\\ \midrule
0&.37&12&.33&.89&2&1.15&.212&.83\\
.37&.50&13&1&.79&13/6&1.11&.125&.49\\
.50&.65&18&1.19&.64&117/28&1.87&.079&.49\\
.65&.75&23&1.36&.50&27/4&2.41&.066&.54\\ \bottomrule
\end{array}
\]
For \(J\) replace \(n,k\) in the error terms by \(35,12\)
and take \(\alpha=a\), since
\(\alpha/(1-\alpha^2)\le12/7<\tfrac12\log(35\pi/2)\).
For \(\xi\) use \(\xi\ge\sqrt{1-b^2U_0^2}\).
In the last two rows \(q\ge9\), so \(k/h=2k/(q-1)\le(9/4)b/(1-b)\).
Insert the displayed bounds in \(H\) with \(U\le U_0\)
and \(1-\alpha^2\le 1-a^2\). The last column follows by
multiplying the bound on \(R_0\) by \(1.25+H m_0^{1/3}\) using
the indicated upper bound on \(H\).

\subsection{Beyond the last critical point}

Continue to assume \(\alpha\le3/4\), and take
\(t>\omega_k,\ d>d_0\). Put \(\varepsilon=1-t=d/s_n\),
\(W=r_{k+1}/(q-1)=(n+k+1)/(2k+3)\).
For the \(q-1\) roots \(z_i\) of \(B_1\), the numbers
\(w_i=(1-z_i)^{-1}\) have mean \(W\). Thus
\[
 \frac{B_1(t)}{B_1(1)}=\prod_i(1-\varepsilon w_i)
 \le(1-\varepsilon W)^{q-1},\qquad
 \phi(t)=\sum_i\frac{w_i}{1-\varepsilon w_i}
 \ge\frac{r_{k+1}}{1-\varepsilon W},
\]
by the arithmetic mean inequality and convexity. Since \(A\)
increases from \(A(\omega_k)\), \eqref{bd:outside} gives
\[
 \frac{V}{D_k}\le\tau_k+1.22(1-\varepsilon W)^q .
\]
Indeed \(r_k/r_{k+1}\le (1+2/25)(9/8)<1.22\).

By \eqref{bd:central} and the \(R_0\) column of the preceding table,
\(\tau_kD_k/M_k(L)<.212\).
For the second put \(G=-q\log(1-\varepsilon W)-n\Delta\).
If \(0<\alpha\le .37\), then
\(\varepsilon W\ge\alpha(1+\alpha)/(.78\cdot2.25)\).
By \eqref{bd:gaps},
\(G\ge k(1-.37^2)(1/(.78\cdot2.25)-.0731)>.428k\).
The ratio of the second contribution to \(M_k(L)\) is at most
\[
 3.2\cdot1.22\sqrt{2\pi k}\,\exp(.01-.33-.428 k)<.15
 \quad(k\ge12).
\]
For the other three rows use
\(\varepsilon W\ge w=.37(1+a)/(.78(2+3/m_0))\).
Since \(\Delta<.029\), the respective lower bounds for
\(G/n\) from \(-(1-b)\log(1-w)-.029\) are
\(.143,.110,.085\).
The corresponding ratios are at most
\(3.2\cdot1.22\sqrt{\pi n}\exp(.01-J_0-G)\),
hence less than \(.11,.27,.55\), respectively, on using
\(n=35\) in these decreasing upper bounds.

\subsection{The upper quarter}

It remains to handle \(\alpha>3/4,\ q\ge4\).
Here it is convenient to go down from the top derivative.
The successive ratios \(r_j\) give
\[
 D_k=\frac{s_n^q}{q!}\prod_{i=1}^q
 \left(1-\frac{i-1}{2n-i}\right).
\]
In the product for \(c_q\) from \eqref{wi:ratio},
\(\cos((i-1)\pi/(2n))\) is at least the corresponding factor
in parentheses, since \(\pi^2(i-1)/(8n)<.31\).
Bounding the sines by their arguments we find
\begin{equation}\label{bd:upper}
 \frac{M_k(L)}{D_k}\ge\frac1{3.2}
 \left(\frac{2n}{\pi s_n}\right)^q>\frac{.816^q}{3.2}.
\end{equation}

For \(j=k,k+1\), put \(v=n-j,\ \nu=v/n\).
We claim that
\begin{equation}\label{bd:small}
 \tau_j<.044\cdot .816^v .
\end{equation}
In fact
\[
 P_j^2=\frac{\binom{2j}j}{4^j}\frac{n}{v}
 \binom{n+j}{v}^{-1}.
\]
Use \eqref{bd:tau}, \eqref{bd:sin2},
\((n/(j+2))^j\le e^{v-2}\),
\(\binom{n+j}{v}\ge(2j)^v/v!\)
and the upper Stirling bounds for \(v!\) and
\(\binom{2j}j/4^j\le e^{1/(24j)}/\sqrt{\pi j}\).
They give
\[
 \tau_j\le
 \left(\frac{2}{\nu(1-\nu)}\right)^{1/4}
 \exp\left(\frac1{24v}+\frac1{48\cdot27}-2\right)
 \left(\frac{e\nu}{2(1-\nu)}\right)^{v/2}.
\]
The right side increases with \(\nu\) at fixed \(v\).
Divide by \(.816^v\). For \(3\le v\le8\) take \(\nu=v/35\).
The logarithm of the resulting bound is convex in \(v\), since
its nonaffine terms are
\((v/2-1/4)\log v-(v/2+1/4)\log(35-v)+1/(24v)\).
The bounds at \(3,8\) are below \(.026,.034\), respectively.
For \(v\ge9\) use \(\nu=1/4\). The resulting ratio decreases
from a value less than \(.044\). This proves \eqref{bd:small}.

If \(t\le\omega_k\), then \(|B_1(t)|\le\tau_{k+1}B_1(1)\),
since from \(\omega_{k+1}\) to \(\omega_k\) the modulus decreases
to zero. Use \(h=(q-1)/2\) and \(r_k\le 7q/6\) in
\eqref{bd:trial}. By \eqref{bd:upper} and \eqref{bd:small},
\[
 \frac{V}{M_k(L)}
 \le3.2\cdot.044\left(\frac53+\frac{28}{9\cdot.816}\right)<.78.
\]

For \(t>\omega_k,\ d>d_0\), \eqref{bd:depth} gives
\(t<1-.50\alpha/(.78(1+\alpha/2))<.651\).
Pairing the opposite roots of \(B_1\) yields
\(B_1(t)/B_1(1)\le t^{q-1}\) and \(\phi(t)\ge(q-1)/t\).
If \(q\ge8\), \eqref{bd:outside} therefore gives
\[
 \frac{V}{M_k(L)}\le3.2\left(.044+
 \frac{7q}{6(q-1)}\left(\frac{.651}{.816}\right)^q\right)<.85.
\]

For \(4\le q\le7\) we retain the cancellation in \(F\).
Let \(b_*\) be the largest root of \(A\), a multiple of the
Gegenbauer polynomial \(C_q^k\) by \cite[preprint, (2.1)]{NN}.
The monic polynomials \(p_i\) proportional to \(C_i^k\) satisfy
\(p_0=1,\ p_1=x\) and, by \cite[Table~18.9.1]{DLMF},
\[
 p_{i+1}=xp_i-a_i^2p_{i-1},\qquad
 a_i^2=\frac14\left(1-\frac{k(k-1)}{(i+k)(i+k-1)}\right).
\]
Thus \(p_q\) is the characteristic polynomial of the symmetric
tridiagonal matrix with zero diagonal and off-diagonal entries
\(a_i>0\), \(1\le i<q\). The row sums give
\[
 b_*^2\le4a_{q-1}^2=1-\frac{k(k-1)}{(n-1)(n-2)}.
\]
Thus \(b_*<.414\) for \(q=4\), and \(b_*<.572\)
for \(5\le q\le7\), taking \(n=35\) in the worst case.

Put \(y=.651\), so \(y>b_*\).
By monotonicity \(F(t)\le F(y)\).
Writing \(r\) for the roots of \(A\), logarithmic differentiation
gives
\[
 F(y)=\frac{A(y)}{\phi(y)}
 \frac{\sum_r(y-r)^{-2}}{\sum_r(y-r)^{-1}}.
\]
For each pair \(\pm r\) the quotient of its two sums equals
\((y^2+r^2)/(y(y^2-r^2))\), increasing with \(r^2\).
The same formula holds for a single zero root. Hence the quotient
is at most its value on the outermost pair. The factor
\((y^2-b_*^2)/(1-b_*^2)\) in \(A(y)/A(1)\) cancels the small
denominator. The remaining factors contribute at most \(y^{q-2}\).
Using \(\phi(y)\ge(q-1)/y\) once more gives
\[
 \frac{V}{M_k(L)}\le
 \frac{3.2\,y^{q-2}(y^2+b_*^2)}
 {.816^q(q-1)(1-b_*^2)}.
\]
This is below \(.74\) at \(q=4\). With \(b_*\) replaced by
\(.572\) it is below \(.69\) at \(q=5\) and decreases thereafter.
This completes the stationary estimate.

\begin{proof}[Conclusion of the proof of Proposition~\ref{bd:range}]
For \(0<d\le d_0\) use \eqref{du:gain}.
Since \(d_0<.37n<s_n\le L/2\), we may maximize
\(|f^{(k)}|\) on \([d_0,L-d_0]\).
At the two ends the same estimate applies with depth \(d_0\).
An interior maximum of positive height is stationary.
For \(\alpha\le3/4\) its height in units of \(M_k(L)\) is bounded
by \(.83\) or by \(.212+.55\), according to its position in the
critical interval. For \(\alpha>3/4\) all the bounds are at most
\(.85\). This proves \eqref{bd:deficit}. Since
\(D_kd_0^k<(n-1)!/(q-1)!\), the second term of the minimum
is greater than \((k/n)r^q/q!\).
\end{proof}
This completes the last case of Theorem~A.

\section{Near equality at the endpoint}\label{stab}

Let \(P\) be the endpoint spline. For small \(h>0\), keep its value
and derivatives through order \(n-1\) fixed at \(L-h\) and reverse
the sign of \(P^{(n)}\) on \((L-h,L)\). This lowers
\(P^{(n-r)}(L)\) by \(2h^r/r!\).
If we allow a partial reversal at depth \(hz\), the loss in these
units becomes a moment of a density between zero and one.
All limiting deficits arise this way.

\begin{theorem}\label{st:body}
Let \(n\ge3\), \(L\ge2s_n\), \(1\le k\le n-2\) and \(q=n-k\).
For \(f\in\mathcal U_n(L)\) write \(e_j(f)=M_j(L)-f^{(j)}(L)\).
As \(f\) ranges over those functions with \(e_k(f)\le 2h^q/q!\),
form the set of vectors
\[
       \left(\frac{r!\,e_{n-r}(f)}{2h^r}\right)_{1\le r<q}.
\]
As \(h\downarrow0\) its Hausdorff distance in the maximum norm from
\begin{equation}\label{st:set}
 \mathcal B_q=\left\{
 \left(r\int_0^\infty z^{r-1}u(z)\,dz\right)_{1\le r<q}:
 \ 0\le u\le1,\quad q\int_0^\infty z^{q-1}u(z)\,dz\le1
             \right\}
\end{equation}
is \(O_n(h)\), uniformly in \(L\ge2s_n\). The functions \(u\)
are measurable. All coordinate maxima of \(\mathcal B_q\) equal one
and occur simultaneously. If one coordinate tends to one along
a family \(f_h\) as above, all do, and
\[
 f_h^{(n)}(L-hz)\longrightarrow 1-2\mathbf1_{[0,1]}(z)
                 \quad\text{in }L^1_{\rm loc}([0,\infty)).
\]
\end{theorem}

\begin{proof}
Take the spline \(P\) of Lemma~\ref{du:geometry}, and write
\(G=G_{N-1}\) for the cardinal spline at \(L\). By
\eqref{du:factor} and \eqref{du:price},
\(0<\mu_j:=G^{(j)}(L)\le D_j\) for \(1\le j<n\).
Choose \(0<a<s_n(1-\cos(\pi/n))\). By Lemma~\ref{du:pack} the
only retained contact in \([L-a,L]\) is \(L\). Decrease \(a\),
in terms of \(n\) alone, so that \(aD_1\le1/2\) and \(2a^n/n!\le1\). Since
\(\|P'\|_\infty\le D_1\), we have \(P\ge1/2\) there.
For \(0<t<a\) we have
\begin{equation}\label{st:kernel}
 K_j(L-t)=\frac{t^{n-j-1}}{(n-j-1)!}
           -\mu_j\frac{t^{n-1}}{(n-1)!}
 \ge\frac{t^{n-j-1}}{2(n-j-1)!},
\end{equation}
after a further decrease of \(a\), since \(\mu_j\le D_j\). As the kernels vanish at the knots,
there is no knot in \((L-a,L)\).

Put \(v(t)=(1-f^{(n)}(L-t))/2\). Subtracting \eqref{du:formula}
for \(f\) from that for \(P\) gives, for \(k\le j<n\),
\begin{equation}\label{st:split}
 e_j(f)=B_j+2\int_0^a K_j(L-t)v(t)\,dt,\qquad
 0\le B_j\le C_n B_k\quad(k<j<n).
\end{equation}
Here \(B_j\) collects the node contributions and the kernel integral
over \([0,L-a]\) in the original coordinate. Each contribution is
nonnegative by \eqref{du:price}, also for \(j=k\). To compare them,
expand the quotient in \eqref{du:factor} into monomials and put
\(w=x-L\). Up to a common sign, each summand is a positive multiple
of \(R(w)=w^e\prod_{i=1}^p(w+c_i)\), where \(e=0\) or \(1\).
All knots, the added kernel knot and all retained contacts except
\(L\) lie at or to the left of \(L-a\), so \(c_i\ge a\). For
derivative order \(b\ge1\) we have
\[
 R^{(b+1)}(0)\le\frac{(b+1)p}{(b+1-e)a}R^{(b)}(0)
                \le\frac{2p}{a}R^{(b)}(0).
\]
Indeed, delete one index from each product of \(b+1-e\) reciprocals
to compare the two elementary symmetric sums. Since \(p\le n-1\),
iteration and the common signs in \eqref{du:orient} give the claim.

Write \(b_j=\mu_j(n-j-1)!/(n-1)!\). For a feasible \(f\) choose
\[
 u(z)=\mathbf 1_{\{0<hz<a\}}\big(1-b_k(hz)^k\big)v(hz).
\]
By \eqref{st:split} this satisfies the constraint in \eqref{st:set}.
The contribution of \(B_{n-r}\) after rescaling is \(O_n(h^{q-r})\).
The difference in the two remaining weights costs at most
\[
 C_n h^{-r}\int_0^a t^{r-1+k}v(t)\,dt
           =O_n(h^{\min(k,q-r)}).
\]
Split at \(h\), using \(v\le1\) below it and
\(\int_0^a t^{q-1}v(t)\,dt=O_n(h^q)\) above it.

Conversely, take \(u\) in \eqref{st:set}. Keep \(P\) up to \(L-a\)
and prescribe the \(n\)th derivative at \(L-t\) to be \(1-2u(t/h)\)
for \(0<t<a\). Integrating from \(L-a\) decreases \(P\) by at most
\(2a^n/n!\) on this segment. Since \(P\ge1/2\) there, the new
function is admissible. Its normalized deficits are exactly the
moments truncated at \(a/h\). Each discarded tail is at most
\((r/q)(h/a)^{q-r}\). The same estimate and weak-star compactness
on bounded intervals show that \(\mathcal B_q\) is compact.

Finally the integral of \(z^{r-1}-z^{q-1}\) against \(u\)
is maximized by \(\mathbf1_{[0,1]}\), which exhausts the constraint.
This proves the simultaneous maximum. If any one coordinate tends
to one, the integral of \(|u-\mathbf1_{[0,1]}|\) against
\(|z^{r-1}-z^{q-1}|\) tends to zero. Deleting short intervals around
zero and one gives local \(L^1\) convergence. The uniform tail bound
then gives convergence of every coordinate. Since \(1-b_k(hz)^k\to1\)
uniformly on bounded intervals, the definition of \(u\) gives the
asserted limit of \(f_h^{(n)}\).
\end{proof}

Figure~\ref{fig:body} shows the first case with two higher derivatives.

\begin{corollary}\label{st:picture}
In Theorem~\ref{st:body} take \(k=n-3\ge1\). The possible limits
of \((x,y)=(e_{n-1}/(2h),e_{n-2}/h^2)\) form precisely the region
\[
           0\le x\le1,\qquad x^2\le y\le\sqrt{x(4-x^3)/3}.
\]
\end{corollary}
\begin{proof}
In \eqref{st:set} fix \(x=\int u>0\) and \(y=2\int zu\).
Among densities bounded by one and of mass \(x\), the least first
moment is attained by the indicator of \([0,x]\), by comparing on
either side of \(x\). Hence \(y\ge x^2\).
For a prescribed center \(c=y/(2x)\), the interval of length \(x\)
centered at \(c\) lies in the half-line. Its indicator minimizes
\(\int(z-c)^2u(z)\,dz\) by the same comparison with the level
\(x^2/4\). Consequently
\[
  1\ge3\int z^2u(z)\,dz\ge 3xc^2+x^3/4=3y^2/(4x)+x^3/4 .
\]
Conversely that interval realizes every admissible pair. Mass zero
gives just the origin.
\end{proof}

\begin{figure}[!htb]
\centering\small\setlength{\abovecaptionskip}{5pt}
\begin{tikzpicture}[x=4.25cm,y=4.25cm,>=Latex,font=\small,
 upper/.style={sea,line width=1pt},
 lower/.style={rust,line width=1pt,densely dashed},
 tick/.style={black,line width=.4pt},
 guide/.style={black!52,line width=.3pt,densely dotted},
 lead/.style={black!65,line width=.35pt}]
\fill[sea!9]
 plot[domain=0:1,samples=121] ({\x*\x},{sqrt(\x*\x*(4-(\x*\x)^3)/3)})
 -- plot[domain=1:0,samples=61] (\x,{\x*\x}) -- cycle;
\draw[guide] (0,1)--(1,1)--(1,0) (.5,0)--(.5,.25)
 (0,.25)--(.5,.25) (0,.80363756)--(.5,.80363756);
\draw[->] (-.03,0)--(1.13,0) node[right] {\(x=e_{n-1}/(2h)\)};
\draw[->] (0,-.03)--(0,1.13) node[above] {\(y=e_{n-2}/h^2\)};
\foreach \t/\lab in {.5/{\tfrac12},1/1}
 \draw[tick] (\t,0)--(\t,-.022) node[below] {\(\lab\)};
\foreach \t/\lab in {.25/{\tfrac14},.80363756/{\sqrt{31/48}},1/1}
 \draw[tick] (0,\t)--(-.022,\t) node[left] {\(\lab\)};
\node[below left] at (0,0) {\(0\)};
\draw[upper] plot[domain=0:1,samples=121]
 ({\x*\x},{sqrt(\x*\x*(4-(\x*\x)^3)/3)});
\draw[lower] plot[domain=0:1,samples=61] (\x,{\x*\x});
\draw[->,line width=.6pt,shorten >=2pt] (.5,.25)--(.5,.80363756);
\fill (.5,.25) circle (1.55pt) (.5,.80363756) circle (1.55pt)
 (1,1) circle (1.55pt);
\node[below right=-1pt] at (.5,.25) {\(A\)};
\node[below right=-1pt] at (.5,.80363756) {\(B\)};
\node[right] at (1,1) {\(u=\mathbf 1_{[0,1]}\)};
\node at (.27,.35) {\(\mathcal B_3\)};
\node[sea,anchor=west,font=\footnotesize] at (.02,.926)
 {\(y=\sqrt{x(4-x^{3})/3}\)};
\draw[lead] (.30,.881)--(.34,.670);
\node[rust,anchor=west,font=\footnotesize] at (.76,.36) {\(y=x^{2}\)};
\draw[lead] (.77,.385)--(.705,.497);
\begin{scope}[shift={(1.83,.01)},x=2.70cm,y=1.12cm]
\foreach \yo/\leftend/\rightend/\sty in {2.5/.55363756/1.05363756/upper,0/0/.5/lower}{
 \begin{scope}[shift={(0,\yo)}]
 \fill[black!9] (\leftend,0) rectangle (\rightend,1);
 \draw[guide] (.5,1)--(1.32,1);
 \draw[->] (-.05,0)--(1.44,0) node[right] {\(z\)};
 \draw[->] (0,-.08)--(0,1.42) node[left] {\(u\)};
 \draw[tick] (0,1)--(-.035,1) node[left] {\(1\)};
 \foreach \t/\lab in {.5/{\tfrac12},1/1}
  \draw[tick] (\t,0)--(\t,-.09) node[below] {\(\lab\)};
 \node[below left] at (0,0) {\(0\)};
 \draw[\sty] (0,0)--(\leftend,0)--(\leftend,1)--(\rightend,1)
  --(\rightend,0)--(1.32,0);
 \end{scope}}
\draw[rust,line width=.65pt,densely dashed] (0,3.5)--(.5,3.5)--(.5,2.5);
\draw[->,line width=.6pt] (.25,3)--(.80363756,3);
\fill (.25,3) circle (1.1pt);
\draw[tick] (.80363756,2.5)--(.80363756,2.41) node[below] {\(c\)};
\node[anchor=west] at (.06,4.2)
 {\(B\qquad u=\mathbf 1_{[c-1/4,\,c+1/4]},\quad c=\sqrt{31/48}\)};
\node[anchor=west] at (.06,1.62) {\(A\qquad u=\mathbf 1_{[0,1/2]}\)};
\node[anchor=west] at (1.52,3) {\(3\int z^2u\,dz=1\)};
\node[anchor=west] at (1.52,.5) {\(3\int z^2u\,dz=\tfrac18\)};
\end{scope}
\end{tikzpicture}
\caption{The limiting deficits for \(k=n-3\). At \(x=1/2\) the indicator
of \([0,1/2]\) minimizes \(y\) at \(A\). Sliding the interval to the right
traces the segment \(AB\) until \(3\int z^2u(z)\,dz=1\), where \(y\) is
maximal for this \(x\). Both coordinates attain their maxima at \((1,1)\).}\label{fig:body}
\end{figure}

\subsection{The cost of keeping the endpoint spline}

For sufficiently small \(d>0\), the endpoint spline is no longer
optimal at \(L-d\). Two losses occur on different scales. The sharp bound drops linearly in \(d\), while the gap between it and the spline is of order \(d^n\). The coefficient in this last estimate enters the
second term of the joint deficit estimate.

\begin{theorem}\label{st:second}
Fix \(n\ge3\) and \(L\ge2s_n\). Let \(P\) be any spline as in Lemma~\ref{du:geometry}.
Let \(G\) be the cardinal spline of degree \(n-1\) at \(L\) for its
knots and retained contacts, and put \(\mu_k=G^{(k)}(L)\).
For \(1\le k<n\),
\begin{equation}\label{st:spatial}
 m_k(L-d;L)-P^{(k)}(L-d)=\frac{2\mu_k}{n!}d^n+o(d^n)
                \qquad(d\downarrow0).
\end{equation}
For \(1\le k<j<n\), put \(q=n-k,\ r=n-j\). With \(f\in\mathcal U_n(L)\)
and \(e_i(f)=M_i(L)-f^{(i)}(L)\),
\begin{equation}\label{st:joint}
 \sup_{e_k(f)\le 2h^q/q!}e_j(f)
 =\frac{2h^r}{r!}
   +\frac{2\mu_k}{n!}\frac{(q-1)!}{(r-1)!}h^{r+k}
   +o(h^{r+k})\qquad(h\downarrow0).
\end{equation}
\end{theorem}

Indeed, on the last piece Taylor's formula gives
\(P^{(k)}(L-d)=M_k(L)-dM_{k+1}(L)+O(d^2)\), with \(M_n(L)=1\)
in this identity. Thus \eqref{st:spatial} gives the first-order loss.

\begin{proof}
Put \(q=n-k\) and take \(a\) as in \eqref{st:kernel}.
At \(L-d\) all nodal coefficients and the kernels before \(L-a\)
retain their endpoint signs for small \(d\), by Taylor expansion
and the consecutive derivative comparison in the proof of
Theorem~\ref{st:body}. Zero polynomials contribute nothing.
The remaining kernel at \(L-t\) is
\[
 \frac{(t-d)_+^{q-1}}{(q-1)!}
     -G^{(k)}(L-d)\frac{t^{n-1}}{(n-1)!},
\]
where the numerator of the first term is \(\mathbf1_{\{t>d\}}\)
if \(q=1\). The cost of the formula exceeds its value on \(P\)
by twice the integral of the negative part. The segment \(0<t<d\)
gives \(2G^{(k)}(L-d)d^n/n!\). For \(q>1\) negativity at \(t>d\)
requires \(t-d\le C t^{(n-1)/(q-1)}\). Decrease \(a\) so that
this implies \(t\le2d\). This extra set has length \(o(d)\),
and the negative part on it is \(O(d^{n-1})\). For \(q=1\)
there is no extra set. This proves the upper estimate in
\eqref{st:spatial}.

For \eqref{st:joint}, choose \(\lambda=(q-1)!h^{r-q}/(r-1)!\)
so that the leading terms of the two kernels agree at \(t=h\).
Since \(r<q\), \(\lambda\to\infty\), and \eqref{st:split} gives
\(B_j-\lambda B_k\le0\) for small \(h\). The kernel difference
in \(e_j-\lambda e_k\) on the last segment is
\[
 \frac{t^{r-1}}{(r-1)!}\big(1-(t/h)^{q-r}\big)
       +(\lambda\mu_k-\mu_j)\frac{t^{n-1}}{(n-1)!}.
\]
It is positive on \((0,h)\) for small \(h\). With
\(b_k=\mu_k(q-1)!/(n-1)!\), positivity implies
\((t/h)^{q-r}(1-b_k t^k)\le1\), hence first \(t=O(h)\) and
then \(t\le h(1+O(h^k))\). Beyond \(h\) the positive part
integrates to \(O(h^{r+2k})\), by the last summand. Integrating on
\((0,h)\), doubling and adding \(\lambda 2h^q/q!\) proves the
upper bound.

\paragraph{A perturbation attaining both bounds.}
A sign reversal over length \(w\) costs \(2w^n/n!\) in the value at
\(L\). To restore it without changing the other retained values to
first order, we vary the spline in the direction of its last cardinal.
Continue the cardinal \(G\) to \([0,L]\) by its polynomial on
the first piece. For small \(w>0\) let \(\rho=2w^n/n!\).
Write
\[
 P(x)=p(x)+\sum_i A_i(x-\eta_i)_+^n,\qquad
 G(x)=g(x)+\sum_i B_i(x-\eta_i)_+^{n-1}.
\]
Here every \(A_i\ne0\). Since
\(\partial_\eta(x-\eta)_+^n=-n(x-\eta)_+^{n-1}\), we replace
\(p\) by \(p+\rho g\) and each \(\eta_i\) by
\(\eta_i-\rho B_i/(nA_i)\). This realizes
\(P+\rho G+O(\rho^2)\) uniformly, with the same estimate for
derivatives through order \(n-1\) on a fixed terminal interval
away from all the knots. The highest derivative still has modulus
one. Now subtract \(2(x-L+w)_+^n/n!\), reversing it on the
last interval of length \(w\).

We justify the amplitude constraint, including at a threshold.
The perturbed spline is increasing near \(L\), since
\(P'(L)=M_1(L)>0\) by \eqref{du:price}
and the last correction has derivative \(O(w^{n-1})\). Its value at \(L\)
is \(1+O(\rho^2)\). At every other retained contact
\(G\) vanishes. There are no further contacts except the omitted
left endpoint at a threshold. Indeed \(N+1\) alternating contacts
force a threshold by the perfect spline theorem. Among \(N+1\)
contacts a successive equal-sign pair would supply, in addition
to at least \(N-1\) interior contact zeros of \(P'\), another
Rolle zero between the pair.

At a threshold denote the full list by
\(y_0<\cdots<y_N=L\). Counting the zeros of \(P'\) on either side
of each knot as in Lemma~\ref{du:geometry} gives
\(y_i<\eta_i<y_{n+i-1}\). Thus dropping either end gives an
invertible interpolation matrix. The determinants in a common
basis have the same sign, since the nodes
\(z_j(t)=(1-t)y_j+ty_{j+1}\), \(0\le j<N\), satisfy
\eqref{du:cuts} for \(0\le t\le1\). When knots are present,
\(y_1<\eta_1\) and \(\eta_\ell<y_{N-1}\), so all these lists
straddle every knot. By
replacing the last row of the right list with the row at \(y_0\),
\[
 G(y_0)=(-1)^{N-1}
 \frac{\det(\text{matrix on }y_0,\ldots,y_{N-1})}
      {\det(\text{matrix on }y_1,\ldots,y_N)} .
\]
This sign opposes \(P(y_0)=(-1)^N\). Thus at every contact away
from the final segment, \(P G\le0\). Any excess of the modulus
above one is \(o(\rho)\). Otherwise excess points on a sequence
have a subsequence tending to a contact at which \(PG>0\).
Dividing by the larger of one and the new sup norm therefore
changes every bounded lower derivative by \(o(\rho)\).

Taking \(w=d\), the truncated power makes no contribution to
the \(k\)th derivative at \(L-d\). This proves the lower bound
in \eqref{st:spatial}. At \(L\) the deficits are
\[
 e_i=\frac{2w^{n-i}}{(n-i)!}-\frac{2\mu_iw^n}{n!}+o(w^n).
\]
Choose \(w=h[1+(\mu_k(q-1)!/n!-\varepsilon)h^k]\) for fixed
\(\varepsilon>0\). The \(k\)th deficit is then below its budget
for sufficiently small \(h\). Substitution for \(i=j\), followed
by \(\varepsilon\downarrow0\), gives \eqref{st:joint}.
\end{proof}

\section{When the sharp constants leave their critical values}\label{exit:section}

Keep the two unit bounds on $[0,2Rs_n]$. How long does the critical
value $D_k$ persist? For $n\ge4$ all orders leave it at the same length,
and the first loss has the same exponent.

\begin{lemma}\label{exit:common}
Let $n\ge3$ and $L\ge2s_n$. Every $f\in\mathcal U_n(L)$ maximizing
one signed value $f^{(k)}(L)$, $1\le k<n$, maximizes them all.
\end{lemma}
\begin{proof}
The common spline of Karlin and Pinkus \cite{KarlinEnd,Pinkus}
attains equality in \eqref{du:price}. Equality forces its values at
every node of nonzero weight and its top derivative almost everywhere
where the kernel is nonzero. By \eqref{du:factor},
each nonzero final piece has derivatives of one strict sign at $L$
in every order from $1$ to $n-1$. A zero piece contributes nothing
in any order. The equality conditions are therefore the same for all $k$.
\end{proof}

\paragraph{Intervals of constancy.}
If $M_k(L)=M_k(L')$ for one order with
$2s_n\le L<L'$, equality holds for all orders. Restrict an optimizer
on the longer interval to its last $L$ units and apply the lemma.

For $n\ge3$ every spline threshold $L$ lies inside an interval
on which all the constants are fixed.
At a threshold, \eqref{du:formula} needs only $[z_0,L]$ since the first
retained contact $z_0$ is positive and every knot follows it. Thus the
constants persist down to $L-z_0$. After reflection and rescaling,
this is the interval ending at the penultimate contact in the theorem
of Schoenberg and Cavaretta \cite[Theorem~4]{SC}.
To extend to the left, take $0<c<z_0$
and subtract $\varepsilon P(0)(c-t)_+^n/n!$ from $P$. Since
$P(0)=(-1)^{n+\ell}$, this reduces the modulus of the top derivative on
$[0,c]$. The only contact there is at zero, where the change is strictly
inward. For small $\varepsilon>0$ the perturbed polynomial piece thus
continues a little past zero within both bounds, leaving the right
endpoint values unchanged.

Now allow any $R=L/(2s_n)>0$. On $[1-2R,1]$ put
$F(x)=f(s_n(x+2R-1))$. Thus $\|F^{(n)}\|_\infty\le \sigma_n=s_n^n$ and
$F^{(k)}(1)=s_n^k f^{(k)}(L)$.

For $n=2,3$ the constants are fixed for $R\ge1$ \cite[p.~302, (22)]{SC}.
Continue $T_2$ to the left of zero by the constant
$-1$. For $T_3$ continue to the left of $-1/2$ by successively
reflecting the arc on $[-1/2,1/2]$ at its extrema. The joins are
$C^1$ and $C^2$, respectively, and preserve the bounds.

Schoenberg and Cavaretta \cite[Theorem~1]{SC} found the shortest
interval giving the critical bound and characterized equality there.
For $n\ge4$ we determine the longest such interval. To reach its
left endpoint, reverse the sign of the top derivative at the first
retained extremum of $T_n$.

\begin{theorem}\label{exit:plateau}
Let $n\ge4$, $a=\cos(\pi/n)$ and $H(x)=T_n(x)-2^n(x-a)^n$.
Let $X_n$ be the first solution of $H(x)=1$ with $x>1$. Put
$R_-=(1+a)/2$ and $R_n=(1+X_n)/2$. For every $1\le k<n$,
\[
 M_k(2Rs_n)=D_k\quad\Longleftrightarrow\quad R_-\le R\le R_n .
\]
For $R_-<R<R_n$ the signed right-endpoint values have infinitely many
common maximizers. At $R=R_-$ and $R=R_n$ each has the same unique
maximizer. Moreover,
$R_n-1\sim(\pi/n)^{2n}/(2n^2)$ as $n\to\infty$.
\end{theorem}
\begin{proof}
For $x>a$ the quotient
\[
 \frac{T_n'(x)}{n2^{n-1}(x-a)^{n-1}}
 =\prod_{T'_n(z)=0,\ z<a}\left(1+\frac{a-z}{x-a}\right)
\]
decreases from infinity to one. Thus $H$ rises from $-1$ to a
single maximum, then decreases. Put $u=1-a$. We have $H(1)<1$ and
$H(1+u)>1+n^2u-(4u)^n>1$. Indeed $T_n'$ is increasing to the right
of $1$, $n^2u\ge2$ and $4u<1$ for $n\ge5$. For $n=4$ use
$1/4<u<1/3$. Hence $1<X_n<1+u$ and $H'(X_n)>0$.
Writing $A=(2u)^n$, we have $H(1)=1-A$ and $H'=n^2(1+o(1))$
uniformly on $[1,1+2A/n^2]$. This follows from
$T_n'(\cosh y)=n\sinh(ny)/\sinh y$ and $u\sim\pi^2/(2n^2)$.
Thus $X_n-1\sim A/n^2$, with $A=(\pi/n)^{2n}(1+O(1/n))$.

For $0<R<R_-$ write $c_j=\cos(j\pi/n)$ and
$V(x)=\prod_{j=0}^{n-2}(x-c_j)$. On $[1-2R,1]$ every contact of $T_n$
is among these roots. Since $V'(c_j)$ has sign $(-1)^j$, for small $h>0$ the sign of $V(c_j-h)$ is $(-1)^{j+1}$
and $V^{(k)}(1-h)>0$ for $1\le k<n$ by expansion at $1$. Thus
$T_n(x)+\varepsilon V(x-h)$ increases all endpoint derivatives within the
bounds for small $\varepsilon>0$. Indeed the perturbation points inward
near the contacts, and there is uniform slack elsewhere.

For $R\ge R_-$ the interval contains $[-a,1]$. Apply the critical
endpoint formula starting Taylor integration at $-a$. Its $n$ retained
extrema lie in $[-a,1]$ and give nonzero cardinal polynomials. For $-a<v<1$ the residual
cannot vanish on its last piece, since it would then be a nonzero
multiple of $(v-x)_+^{n-1}$ vanishing at $-a$. By Lemma~\ref{du:signs}
this gives the upper bound $D_k$, with equality for a positive endpoint
derivative only if $F^{(n)}=\sigma_n$ almost everywhere on $[-a,1]$ and
$F=T_n$ at the retained nodes. Thus $F=T_n$ throughout $[-a,1]$.
On $[R_-,1]$ Eriksson \cite{Eriksson} proved the corresponding
bound for the global norm.

Take $Q(x)=T_n(x)-(-1)^n2^n(-a-x)_+^n$. Its top derivative is $-\sigma_n$ on
the left of $-a$ and $\sigma_n$ on the right. Since $(-1)^nQ(-x)=H(x)$ for
$x\ge a$, $Q$ attains the bound up to $R_n$. For $R_-<R<R_n$ any
sufficiently small decrease of the coefficient $2^n$ gives another
maximizer. Conversely, Taylor's formula to the left of $-a$ forces
$(-1)^nF(-x)\ge H(x)$ for $a\le x\le2R-1$.
This is impossible just past $X_n$. At $X_n$ equality is forced.
The integral remainder has strictly positive weight almost everywhere,
so $F^{(n)}=-\sigma_n$ on the added interval almost everywhere. This fixes $Q$.
Compact attainment gives the strict assertion.
\end{proof}

\begin{proposition}\label{exit:onset}
Fix $n\ge4$. Let $p_*$ be the cardinal polynomial at $-a$ for the
$n$ retained extrema, and let $\gamma=2H'(X_n)/(n2^n(X_n-a)^{n-1})$.
For $\delta=R-R_n\downarrow0$,
\[
 D_k-M_k(2Rs_n)
 =\frac{2^n\gamma^n}{s_n^k}|p_*^{(k)}(1)|\delta^n+o(\delta^n),
 \qquad 1\le k<n.
\]
For all sufficiently small $\delta>0$, each signed right-endpoint value
has the same unique maximizer.
\end{proposition}

\begin{proof}
At $R_n$ the knot coincides with the extremum $\xi_1^0=-a$.
As $R$ increases the knot moves to first order while the extremum
does not. The truncated power converts this displacement into a loss
of order $\delta^n$.

Seek a spline
$P(x)=T_n(x)+p(x)-(-1)^n2^n(\eta-x)_+^n$, $\deg p<n$,
with values $(-1)^{n-i}$ at $\xi_0=1-2R<\xi_1<\cdots<\xi_n=1$
and $P'(\xi_i)=0$ for $0<i<n$. At $R_n$ we have $p=0$,
$\eta=-a$ and $\xi_i^0=\cos((n-i)\pi/n)$ for $i\ge1$.
In the linearization the $n$ right values determine $p$ by
interpolation, the left value determines $\eta$, and the stationary
equations determine the interior nodes since $T_n''(\xi_i^0)\ne0$.
The two truncated powers in the value and stationarity equations are
$C^1$ even when $\eta=\xi_1$. The implicit function theorem gives a
$C^1$ branch. At $R_n$ differentiation gives $\dot p=0$ and
$\dot\xi_i=0$ for $0<i<n$. The left value equation gives
$2H'(X_n)=n2^n(X_n-a)^{n-1}\dot\eta$, so $\dot\eta=\gamma>0$.
Thus $\xi_1<\eta<\xi_2$. By $C^2$ convergence, $P''$ stays nonzero near
each old critical point, including the splice, and $P'$ stays
away from zero elsewhere, including the endpoints. Thus there are
no further critical points and $|P|\le1$.

After rescaling, the alternating contacts satisfy \eqref{du:cuts}.
The sign argument of Lemma~\ref{du:signs} applies to this list.
Together with the alternation of the values and of the top derivative
it proves optimality.
Every cardinal has a nonzero final piece, since otherwise it would
be a multiple of $(\eta-x)_+^{n-1}$ vanishing at one of the two
left nodes $\xi_0,\xi_1$. The same holds for the residual at $\xi_0<v<1$,
$v\ne\eta$. Otherwise it would be a linear combination of
$(\eta-x)_+^{n-1}$ and $(v-x)_+^{n-1}$ vanishing at both left nodes.
These two conditions are independent, by triangularity for $v\le\xi_1$
and strict monotonicity of $(v-x)/(\eta-x)$ for $v>\xi_1$ on
$[\xi_0,\xi_1]$. The jump at $v$ rules this out. Equality fixes the
top derivative and the prescribed values. Two maximizers with positive
sign then differ by a polynomial of degree below $n$ with at least $n$
zeros, so they coincide.

In any fixed coefficient norm, stationarity gives
$\xi_i-\xi_i^0=O(\|p\|+\delta^{n-1})$ for $0<i<n$.
Since the change in $T_n$ at an extremum is quadratic, interpolation
at the $n$ right nodes gives $\|p\|=O(\|p\|^2+\delta^n)=O(\delta^n)$.
Only the first right node sees the splice. There
$\eta-\xi_1=\gamma\delta+o(\delta)$, hence
$p/\delta^n\to(-1)^n2^n\gamma^n p_*$ coefficientwise.
As $p_*^{(k)}(1)$ has sign $(-1)^{n-1}$, differentiation and rescaling
give the formula.
\end{proof}

\section{Concluding remarks}\label{conclusion}

How much does the far endpoint affect the sharp constant?
We compare the critical interval with the half-line as the order
of differentiation grows. Write \(M_k(\infty)\) for the half-line
endpoint supremum in Lemma~\ref{wi:lower}. By translation this is
also the sharp bound on the entire half-line, the problem studied
by Schoenberg and Cavaretta \cite{SC}.

\begin{proposition}\label{end:ratesprop}
Let \(k=k(n)\) with \(k/n\to\alpha\in(0,1)\).
With \(B,C\) as in \eqref{bd:rates},
\begin{equation}\label{end:rates}
 \lim_{n\to\infty}\frac{\log M_k(\infty)}n=B(\alpha),\qquad
 \lim_{n\to\infty}\frac{\log M_k(2s_n)}n=C(\alpha).
\end{equation}
\end{proposition}
The half-line limit gives \(e^{B(\alpha)}\) for the \(n\)th root in
Balazard's Question~8.10 \cite{Balazard}. It already follows from the
bounds stated by Malliavin \cite[11.3.4, 14.4--14.6]{Malliavin},
\[
 \tfrac18 < e^{-nB(k/n)}M_k(\infty)<(2^{10}e/\pi)\log n .
\]
Scaling the argument and the amplitude normalizes both norms.
Translation takes the evaluation point to zero. Averaging over forward
translates with a smooth approximate identity preserves the bounds
and recovers every lower derivative at zero in the limit. We give an
independent proof. The same exponent occurs in Kalyabin's \(L^2\) trace
asymptotics \cite[Corollary~5]{Kalyabin}. For comparison, Matorin's
upper bound \cite{Matorin} gives the rate \(C(\alpha)\), and
Stechkin's lower bound \cite[(23)]{Stechkin} gives \(-b\log b\)
with \(b=\min(\alpha,1-\alpha)\). See \cite[\S8.4]{Balazard}.

\begin{proof}
The products for \(c_k\)
and \(D_k\) give the respective rates by Riemann summation, separating
\(\log t\) at zero and applying Stirling's formula. At the critical length the constant
is \(D_k\). On the half-line Lemma~\ref{wi:lower} gives the lower
bound. For the upper one use the exponential sum \(\psi\) in
Section~\ref{wi:section} with \(j=k\). Integration by parts gives
\[
 |f^{(k)}(0)|\le\|\psi\|_1+\|\psi^{(n)}\|_1 .
\]
The boundary terms at infinity vanish since all intermediate
derivatives are bounded by restriction to critical windows.

Return to the polynomial \(Q\) and \(\beta=\pi/(2n)\) of
Section~\ref{wi:section}. Write \(-a_l\), \(1\le l\le n\), for its roots.
Then \(\operatorname{Re}a_l\ge\sin\beta\ge1/n\). In the span of \(e^{-a_l t}\)
we have \(\|u\|_1=O(n^{5/2})\|u\|_2\). In fact the functions
with Laplace transforms
\[
  \frac{\sqrt{2\operatorname{Re}a_l}}{z+a_l}
           \prod_{j<l}\frac{z-\overline{a_j}}{z+a_j}
\]
form an orthonormal basis. Partial fractions put them in the span,
Plancherel gives norm one on taking \(z=i\xi\), and the zeros at
\(\overline{a_j}\) give orthogonality to the preceding exponentials.
On the imaginary axis the logarithmic derivative of each transform
has modulus at most \(2n^2\). Thus multiplication by \(t\) has
\(L^2\) norm at most \(2n^2\) on each basis vector and at most
\(2n^{5/2}\) on a unit vector in the span. Apply Cauchy--Schwarz
with weight \((1+t^2)^{-1}\). Both \(\psi\) and \(\psi^{(n)}\)
belong to this span and their squared norms sum to
\(E_k^2=O_\alpha(c_k^2)\) by \eqref{wi:energy}. This proves
\eqref{end:rates}.
\end{proof}

\paragraph{A fixed multiple of the critical length.}
Since \(R_n\to1\), every fixed \(\rho>1\) eventually lies beyond the
constant interval of Theorem~\ref{exit:plateau}. Put
\(a_n(\rho)=n^{-1}\log M_k(2\rho s_n)\), with \(k/n\to\alpha\in(0,1)\).
Stretching \(T_n\) gives the lower rate \(C(\alpha)-\alpha\log\rho\).
The longer interval allows a polynomial of higher degree.

For \(0<b\le1\) set
\[
 G_b(v)=\int_0^b\log\frac{v^2-t^2}{1-t^2}\,dt,\qquad v\ge1 .
\]
Let \(u>1\) be the unique solution of \(G_1(u)=\log\rho\).
Indeed \(G_1\) increases continuously from zero to infinity. For \(1<v<u\) put
\(m=\lfloor vn\rfloor\). If \(j/n\to b\) and \(j\le n\), then
\[
 \frac1n\log\frac{T_m^{(j)}(1)}{T_n^{(j)}(1)}
 =\frac1n\sum_{i=0}^{j-1}\log\frac{m^2-i^2}{n^2-i^2}
 \longrightarrow G_b(v).
\]
At \(b=1\) separate \(\log(1-t)\) and use Stirling's formula.
For \(j=n\) the limit is less than \(\log\rho\). Since
\(\|T_m^{(n)}\|_\infty=T_m^{(n)}(1)\) on \([-1,1]\),
\(T_m(t/(\rho s_n)-1)\) is admissible for large \(n\).
Taking \(j=k\) and then \(v\uparrow u\), and using restriction, gives
\[
 \max\{B(\alpha),\,C(\alpha)+G_\alpha(u)-\alpha G_1(u)\}
 \le\liminf a_n(\rho)\le\limsup a_n(\rho)\le C(\alpha).
\]
The second lower bound decreases strictly from \(C(\alpha)\) to
\(-\alpha\log\alpha\). Indeed \(G_b'(u)=2\operatorname{artanh}(b/u)\),
so strict convexity of \(\operatorname{artanh}\) gives the decrease.
For the limit use
\(\int_0^b\log(1-t^2)\,dt=g(1+b)-g(1-b)-2b\).
We have \(C>B\) by the positive series following \eqref{bd:gaps},
whereas \(B(\alpha)+\alpha\log\alpha\) is positive. Indeed, it
vanishes at both ends and has second derivative
\(1/\alpha-\pi/\sin(\pi\alpha)<0\). Thus the two lower bounds cross
exactly once. The crossing occurs strictly beyond
\(\exp((C(\alpha)-B(\alpha))/\alpha)\), since \(G_\alpha(u)>0\).

Below this crossing the far endpoint increases the sharp constant
by an exponential factor. At and above the crossing the two lower
bounds leave the size of the increase open.
For fixed \(0<\alpha<1\), is there a finite
\(\rho>1\) for which
\[
 M_k(2\rho s_n)/M_k(\infty)=\exp(o(n))
          \qquad\text{whenever } k/n\to\alpha\ ?
\]
By restriction, one such \(\rho\) would suffice for all larger ones.
Stretching and restriction give
\(0\le a_n(\rho)-a_n(\rho')\le(k/n)\log(\rho'/\rho)\) for \(\rho'\ge\rho\),
so every limiting profile is continuous and nonincreasing.
Does \(a_n(\rho)\) converge for each \(\rho>1\) to a limit depending
only on \(\alpha\) and \(\rho\)?

\appendix
\section{Rational data for the finite comparisons}\label{app:knots}

From the directory containing \texttt{karlin.tex}, run the following
commands with Python 3.9 or later and assertions enabled.
\begin{verbatim}
python3 anc/verify.py karlin.tex
python3 anc/orders.py
python3 anc/bounds.py
\end{verbatim}
The first program reads the tables in this source. The other two
encode their estimates directly. All three use only the standard
library. The \href{https://github.com/michaeliu4/karlin-endpoint/tree/62da5e67c223d1bcdd0fd659bfe56245e2c6618f}{versioned repository}
also contains the programs, a standalone copy of the inputs
(\texttt{data.txt}) and the two-page supplement
\href{https://github.com/michaeliu4/karlin-endpoint/blob/62da5e67c223d1bcdd0fd659bfe56245e2c6618f/endpoint-estimates.pdf}{\emph{Quantitative estimates near an endpoint}}.

The finite checks cover the \(495\) order pairs and \(112\) turning-point
brackets of Section~\ref{fi:sec}, the first eleven orders in
Section~\ref{fx:sec}, the \(33\) bounds in \eqref{fx:signs} and both
polynomial inequalities on each of the \(105\) intervals for \eqref{fx:circle}.
Separate programs check the numerical estimates in
Sections~\ref{du:topsection}--\ref{st:section} and~\ref{bd:section}.

\paragraph{Spline parameters.}
The first table gives the one-switch parameters for \(5\le n\le9\).
For \(10\le n\le34\) use \(l=-u\,10^z,\ h=v\,10^z,\ b_0=0,\ b_1=1\).
Match rows by \(n\) in the tables of brackets and knots. The
number \(m\) of switches equals the number of entries \(a_i\).
The \(m\) brackets \([a_i,a_i+10^{-5}]\) all lie in \((b_m,c)\).
Divide the last column of the knot table by \(10^e\) to obtain
\(b_2,\ldots,b_m\). For example, at \(n=10\) we read
\(m=2\), \(b_2=4.0871\), \((a_1,a_2)=(18.21369,22.31570)\),
\(c=23.62\) and \([l,h]=[-83\cdot10^9,0]\). For \(k=7\) these give
\(\max\{C^*,V\}<0.322\) and \(J>0.594\).

\medskip
{\centering\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{rrrrrr}
\multicolumn{6}{c}{\textit{One switch}}\\[2pt]
\toprule
\(n\)&5&6&7&8&9\\\midrule
\(100c\)&772&916&1060&1204&1349\\
\(100U\)&629&773&917&1061&1205\\
\bottomrule\end{tabular}\par\medskip
\renewcommand{\arraystretch}{0.98}
\begin{tabular}{rlr}
\multicolumn{3}{c}{\textit{Turning-point brackets and right endpoints}}\\[2pt]
\toprule
\(n\)&\(10^5a_i,\quad 1\le i\le m\)&\(10^5c\)\\\midrule
10 & 1821369, 2231570 & 2362000\\
11 & 2046398, 2461287 & 2591000\\
12 & 2272329, 2690761 & 2821120\\
13 & 2498780, 2920319 & 3050460\\
14 & 3282965, 3963508, 4342400 & 4466050\\
15 & 3585405, 4275934, 4653984 & 4778140\\
16 & 3889453, 4586894, 4966912 & 5090340\\
17 & 4194396, 4898433, 5279566 & 5402600\\
18 & 4500344, 5209629, 5592539 & 5714930\\
19 & 5533763, 6509754, 7135768, 7497827 & 7616953\\
20 & 5914130, 6901382, 7530156, 7892373 & 8011333\\
21 & 6295846, 7293344, 7924616, 8286980 & 8405791\\
22 & 6678735, 7685595, 8319138, 8681637 & 8800316\\
23 & 7889344, 9165313, 10042385, 10639999, 10991344 & 11107485\\
24 & 8345392, 9635607, 10517524, 11116371, 11467668 & 11583686\\
25 & 8803040, 10106441, 10992830, 11592792, 11944065 & 12059967\\
26 & 9262110, 10577757, 11468263, 12069284, 12420512 & 12536316\\
27 & 10651047, 12240392, 13375359, 14210337, 14791083, 15135036 & 15249050\\
28 & 11182298, 12788441, 13930253, 14767768, 15349091, 15692958 & 15806869\\
29 & 11715339, 13337223, 14485426, 15325288, 15907172, 16250942 & 16364766\\
30 & 12250001, 13886667, 15040840, 15882906, 16465294, 16808994 & 16922731\\
31 & 13817847, 15733348, 17133898, 18210047, 19021060, 19590083, 19928795 & 20041114\\
32 & 14423982, 16358512, 17767714, 18847900, 19660077, 20229782, 20568102 & 20680424\\
33 & 15032057, 16984574, 18401942, 19485852, 20299296, 20869427, 21207537 & 21319812\\
34 & 16710356, 18942013, 20605029, 21921800, 22962667, 23756133, 24317362, 24651468 & 24762709\\
\bottomrule\end{tabular}\par}

\begin{center}\small\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.16}
\begin{tabular}{rrrrrl}
\multicolumn{6}{c}{\textit{Ranges and knots}}\\[2pt]
\toprule
\(n\)&\(e\)&\(u\)&\(v\)&\(z\)&\(10^e b_i,\quad 2\le i\le m\)\\\midrule
10 & 4 & 83 & 0 & 9 & 40871\\
11 & 4 & 44 & 0 & 11 & 41151\\
12 & 4 & 2607 & 0 & 11 & 41385\\
13 & 4 & 1713 & 0 & 13 & 41584\\
14 & 5 & 5660 & 1 & 15 & 403755, 936509\\
15 & 5 & 5550 & 125 & 17 & 404776, 943308\\
16 & 5 & 593 & 2 & 20 & 405668, 949296\\
17 & 5 & 6860 & 1 & 21 & 406455, 954610\\
18 & 5 & 8600 & 1 & 23 & 407154, 959356\\
19 & 10 & 5705 & 12 & 26 & 40267700604, 92034296739, 170069320034\\
20 & 10 & 9576 & 20 & 28 & 40311569813, 92312281165, 171108677264\\
21 & 10 & 1710 & 4 & 31 & 40351187055, 92564045805, 172054425092\\
22 & 10 & 3235 & 7 & 33 & 40387143712, 92793138439, 172918639822\\
23 & 10 & 3067 & 7 & 36 & 40173139504, 91215058977, 165142849971, 268723046400\\
24 & 10 & 7431 & 15 & 38 & 40197996683, 91369252356, 165688193256, 270252781946\\
25 & 10 & 1897 & 4 & 41 & 40220813068, 91511013740, 166190794660, 271667835609\\
26 & 10 & 5083 & 11 & 43 & 40241831003, 91641792551, 166655494542, 272980602507\\
27 & 12 & 64719 & 5 & 45 & \begin{tabular}[t]{@{}l@{}}4012184740813, 9081799604074, 16321671961313, 26017295236761,\\39054986845232\end{tabular}\\[2pt]
28 & 12 & 21375 & 5 & 48 & \begin{tabular}[t]{@{}l@{}}4013730657408, 9091288139932, 16354505742189, 26104612861850,\\39260548155272\end{tabular}\\[2pt]
29 & 12 & 73812 & 1 & 50 & \begin{tabular}[t]{@{}l@{}}4015166536011, 9100110027145, 16385077496019, 26186083074629,\\39452916853272\end{tabular}\\[2pt]
30 & 12 & 26601 & 1 & 53 & \begin{tabular}[t]{@{}l@{}}4016503771993, 9108333395413, 16413613790437, 26262274528909,\\39633319190734\end{tabular}\\[2pt]
31 & 12 & 44373 & 1 & 56 & \begin{tabular}[t]{@{}l@{}}4009069544936, 9059228096076, 16223163898094, 25659584591340,\\37741877914956, 53574657012248\end{tabular}\\[2pt]
32 & 12 & 19087 & 28 & 59 & \begin{tabular}[t]{@{}l@{}}4010096898989, 9065495264121, 16244607705388, 25715383187563,\\37866701941866, 53835477627993\end{tabular}\\[2pt]
33 & 12 & 85689 & 319 & 61 & \begin{tabular}[t]{@{}l@{}}4011059729917, 9071372681135, 16264737190194, 25767830372008,\\37984235457033, 54081671833991\end{tabular}\\[2pt]
34 & 12 & 16006 & 1 & 65 & \begin{tabular}[t]{@{}l@{}}4006265400376, 9040424642195, 16149411213833, 25428379154044,\\37074517532162, 51536518688387, 70111629162967\end{tabular}\\[2pt]
\bottomrule\end{tabular}
\end{center}

\paragraph{Polynomial bounds in Section~\ref{fx:stationary}.}
Write \(D\) for the third left-hand side of \eqref{fx:signs}.
We multiplied each lower bound by \(10^{12}\) after outward rounding
and rounded down to an integer.
\begingroup\small
\setlength{\arraycolsep}{3.6pt}
\[
\begin{array}{r*{11}{r}}
\toprule
 k&1&2&3&4&5&6&7&8&9&10&11\\ \midrule
 -\Delta&1639022&2292853&2752580&3051266&3233280&3283008&3227762&3097551&2906594&2667894&2394187\\
 N&770492&688197&538165&419985&337122&279441&226945&184040&147785&116570&89667\\
 D&235212&390890&455444&424809&343545&248963&163578&95450&46141&13849&31\\ \bottomrule
\end{array}
\]
\endgroup
\section*{AI statement}
The author directed the research and takes responsibility for the results.
Astra 6.2 helped develop the
arguments, carry out the exact calculations and write the manuscript.
Claude Fable 5.2 and Gemini 4 Neon assisted with mathematical review.

\end{document}